\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Arithmetic collision geometry and generalized absolute shtukas},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathcal A}

\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\R}{\mathcal R}
\newcommand{\T}{\mathcal T}
\newcommand{\OO}{\mathcal O}
\newcommand{\Id}{\mathcal I}
\newcommand{\K}{\mathcal K}
\newcommand{\one}{\mathbf 1}
\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\cH}{\mathcal H}

\newcommand{\wt}{\widetilde}
\newcommand{\ph}{\varphi}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spa}{Spa}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\Bun}{Bun}
\DeclareMathOperator{\Fin}{Fin}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Rep}{Rep}
\title[Arithmetic collision geometry]{Arithmetic collision geometry\\and generalized absolute shtukas}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{Third version, December 2026}
\begin{document}
\begin{abstract}
We study an arithmetic boundary indexed by the partitions of a finite set of legs.
We construct its specialization maps from integral chart sections on punctured
neighbourhoods by splitting a marked untilt on a perfectoid disc.
The resulting gluing uses the image generated by arithmetic neighbourhood maps.
Restriction to separated legs computes its finite local systems.
We match integral lattices on the boundary with Witt vector bundles on marked
perfectoid spaces. Cyclotomic ideals then give explicit commuting modifications.
We compute all morphisms of the resulting bundles and obtain a fully faithful
tensor functor on weights of total degree zero. At a collision the weights add,
whereas the intermediate lattices of an ordered modification can survive cancellation.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Suppose that two modifications of a line bundle are given by multiplication by
a local equation and by its inverse. As long as the two equations belong to
different divisors one can ask for the order at either divisor. When the divisors
coincide, the composite can be the identity. What becomes of the two orders?

There are two natural things to remember. One can keep the intermediate lattice.
One can also keep the two labels, even on a base over which they specify the same
divisor. The first choice leads to convolution. The second asks how the arithmetic
data attached to the two labels specialize. In this paper we study both operations
in a model over
\[
                       S=\Spec\Z[1/23].
\]
The prime $23$ fixes the allowed ramification. In the construction one can replace
it by any nonempty finite set of primes, inverting their product.

\subsection{The construction}
Write $I$ for the set of labels and $\Pi=\pi_1^{\et}(S,\bar\eta)$ for the
fundamental group with respect to a geometric generic point. For two labels
the boundary has a particularly simple description. Put $E=S_{\et}$, the
small \'etale topos. A sheaf on the boundary is a diagram
\begin{equation}\label{intro-arrow}
             F_c\longrightarrow \Delta^*F_o,\qquad
             F_c\in E,\quad F_o\in E\times E .
\end{equation}
Here the product is taken over the topos of sets. The letters $c$ and $o$
stand for the collision and its open complement. The arrow need not be an
isomorphism. It becomes one for locally constant sheaves.

For more labels we put one such arrow at every refinement of a partition,
with the evident transitivity condition. We denote the resulting topos by
$\D_I$. In particular two paths which resolve a triple collision give the
same map to the separated entry. This requirement has arithmetic content.
For instance two independent arrows in \eqref{intro-arrow} can carry a
permutation which is invisible on both entries.

On the other side of the construction we allow each leg to choose a residue
characteristic and an untilt. At a prime $p$ all the legs above $p$ use the
same perfectoid space in characteristic $p$. Their untilts may differ.
The corresponding integral period ring is a single Witt ring. Thus the product
of arithmetic directions on the boundary has a different origin from the product
of rings, which is indexed by the distinct primes.

\begin{theorem}\label{main}
Let $I$ be finite and nonempty. For the boundary $\D_I$ and the marked site
of Section~\ref{sec:site} the following statements hold.
\begin{enumerate}
\item Restriction to separation identifies finite locally constant sheaves
on $\D_I$ with finite continuous $\Pi^I$-sets. At a partition $P$ the
action restricts along the diagonal $\Pi^P\to\Pi^I$.
\item Replacing $\D_I$ by its separated entry in the category of matched
bundles of Section~\ref{sec:matching} induces a symmetric monoidal equivalence.
It respects ordered modifications with fixed boundary.
\item Let $W=(W_w)_{w\in\Z^I}$ be a finitely supported family of finite free
integral representations of $\Pi^I$ with continuous discrete action.
There is a matched bundle $\cH(W)$ with commuting partial modifications.
For the underlying bundles one has
\[
 \Hom(\cH(W),\cH(V))=
 \bigoplus_{v\leq w}\Hom_{\Pi^I}(W_w,V_v).
\]
Here $v\leq w$ means $v_i\leq w_i$ for every $i$. In particular $\cH$ is
fully faithful on the tensor category supported on $\sum_i w_i=0$.
\item On repeating the labels along a surjection $u:I\to J$, the new weight
at $j$ is $\sum_{u(i)=j}w_i$. The modification attached to a shift of $j$
is the product of those attached to the labels above $j$.
\end{enumerate}
\end{theorem}

The Hom formula is integral. For example, on two legs the weights $(1,-1)$
and $(0,0)$ give lines with no nonzero maps in either direction. On the full
diagonal they become isomorphic. It is important here to allow a test with
the two labels at different primes, even when the object of interest is its
restriction to a single prime.

\subsection{A geometric form of the result}
The definition by diagrams suggests the question of whether the
arrows used in the definition can themselves be obtained from
a geometric operation. We give one such construction. We work
over all assignments of primes to labels. Within a prime the
test space is a characteristic $p$ perfectoid affinoid with several
marked untilts. We retain the lifts so that we can translate them.
The separation opens on this site are defined by the absence of
orbit incidence on geometric fibres.

\begin{theorem}\label{mainnative}
For these marked tests one has the following assertions.
\begin{enumerate}
\item On a collision piece indexed by $P$, attach the finer pieces
by taking the image of the restriction units on aligned affine
\'etale neighbourhoods, followed by arbitrary arithmetic maps on the
already constructed open. The resulting functor at $P$ is
\[
                        F\longmapsto\lim_{Q>P}d_{PQ}^*F_Q .
\]
Here $d_{PQ}$ repeats a parent coordinate at its daughters. The
calculation holds on arbitrary sheaves of sets.
\item Iterating gives the boundary $\D_I$ and a geometric morphism
$e:\T_I\to\D_I$ with conservative inverse image. The composite with
the slot map $\D_I\to\R_I$ is integral arithmetic evaluation.
\item For the relative \'etale affine of the Witt rings glued to
the unringed boundary as in Section~\ref{sec:finite}, restriction
to the boundary identifies finite locally constant sheaves with
finite continuous $\Pi^I$-sets.
\end{enumerate}
\end{theorem}

The first two assertions are proved in Theorem~\ref{realization},
the third in Theorem~\ref{finitecomparison}. The image in (1)
is taken inside a specified direct image of sheaves. Taking all
sections of that direct image would already give too many arrows
in two labels. This distinguishes the assertion that the chosen
construction works from a uniqueness statement about all possible
constructions.

For three labels the formula in (1) can be written without a limit
over a poset. Write $P$ for the single block, $D$ for separation
and $Q_1,Q_2,Q_3$ for the partitions with two blocks. Put
$B_i=d_{PQ_i}^*F_{Q_i}$ and $A=d_{PD}^*F_D$. The functor is
\[
                          B_1\times_A B_2\times_A B_3 .
\]
Consequently a specialization to the full collision must remember
three intermediate sections and their common image. A single map
to $A$ would discard sections supported on the intermediate pieces.
Keeping three unrelated maps to $A$ would instead forget the
compatibility at their common refinement.

\subsection{How the proofs fit together}
There are two arguments that can be read separately. The first
starts with the category of diagrams in Section~\ref{sec:boundary}.
Local triviality forces all transitions of a lattice to be invertible.
Once the integral rings and the ideals of Section~\ref{sec:site}
are available, the calculation of the matched bundles only uses
the separated entry. In particular one may read
Sections~\ref{sec:matching} and \ref{sec:weights} without using
the geometric construction of the transition arrows. The integral
test at different primes gives the order on the weights.
Section~\ref{sec:filters} explains how these orders recover
filtrations without a chosen direct sum decomposition.

The other argument concerns the geometry of the boundary on all
sheaves. Section~\ref{sec:germs} gives an abstract calculation by
images and kernel pairs. To apply it one must decide which chart
solutions agree at an incidence, and show that an arithmetic
subobject containing the parent also contains the repeated daughter
germ. Sections~\ref{sec:incidence} and \ref{sec:detect} handle
the first problem and the arithmetic tests. The main geometric step
is Proposition~\ref{propagate}. A disc on which one primitive ideal
moves gives a separated field arbitrarily near the collision. A
finite tree of covers transfers a statement about the closed
restriction to that field. Section~\ref{sec:assemble} then
constructs the evaluation by gluing.

The distinction also matters for the converse questions. Detecting
all lattice maps does not determine all sheaf maps. Conversely
determining the topos on sheaves leaves the choice of its rings and
of the localization on which bundles are compared.
\subsection{Scope and related work}
We use the term \emph{generalized absolute shtuka} for the restricted datum
in Definition~\ref{def:sht}. Its partial shifts act on marked untilts.
Their simultaneous shift is induced by Witt Frobenius. A shift of just one of
two marks on the same ring need not act by a ring endomorphism moving one
divisor and fixing the other.

The role of the integral period ring comes from the theory of Breuil--Kisin--Fargues
modules \cite{BMS} and the interpretation of shtukas in $p$-adic geometry
\cite{Sch,SW}. Our arithmetic input is related to the two-leg comparison
problem of \cite{DA,DT}. There the issue is to recognize a product from a
profinite group equipped with local actions. Here we specify the separated
topos. We prove that adding the indicated collision strata preserves its
finite systems. This does not realize an arbitrary profinite comparison
as a geometric fundamental group. Chojecki \cite{Cho} studies moving legs
by incidence along a flow. We use discrete shifts and retain the integral
lattices at their successive positions.

The gluing formalism is classical \cite{SGA}. See also \cite{Shah} for
stratified reconstruction in higher categories. The choice of the arrow
in \eqref{intro-arrow} is part of our model. Section~\ref{sec:germs}
gives a criterion for a geometric gluing functor to yield this arrow.
We do not deduce the criterion for every absolute space. In particular
the theorem gives neither a canonical absolute base nor a fusion theorem
for complexes of sheaves.

\subsection{Changes in the third version}
Remark~\ref{productinput} now states explicitly that the product structure
of the separated stratum is an input, and refers to \cite{Single} for the
obstruction to obtaining it by gluing local blocks. The references to the
companion manuscripts have been updated. The mathematics is otherwise
unchanged from the second version.

\subsection{Changes from the first version}
The first version \cite{First} gave the criterion of
Theorem~\ref{image} and used the diagram presentation for the
bundle construction. The new geometric argument verifies its
specialization hypothesis for the marked site and constructs the
inverse image $e^*$. We now compare finite covers on the relative
\'etale affines, give a reconstruction of the integral filtrations,
and construct an example beyond equivariantly split coefficients
in Proposition~\ref{nonsplit}. The choice to retain the arithmetic
neighbourhood image remains explicit. The companion manuscripts
are cited for further developments. None of the proofs here requires
a result from them.
\subsection{Conventions}
All topoi are Grothendieck topoi in fixed universes. We write $g^*$ for
inverse image on sheaves. Tensor products of lattices are over $\Z$.
A lattice on a topos is a locally constant sheaf locally isomorphic to
$\Z^r$ for some finite $r$. We use ordinary symmetry, including on graded
objects. All diagrams of inverse images use the canonical composition
isomorphisms. A partition is identified with its set of blocks.

\section{The arithmetic boundary}\label{sec:boundary}

\subsection{Rectangles}
For a finite set $J$ put $\R_J=\prod_{j\in J} E$. One site for this product
has as objects tuples of affine \'etale $S$-schemes of finite presentation,
written $\boxtimes_j X_j$. Coverings are generated by \'etale coverings
in one coordinate at a time. We call such an object a rectangle.
Its associated sheaf is the product of the inverse images of the $X_j$.
One must sheafify the representable presheaves in this description,
in particular on rectangles with an empty factor.

\begin{lemma}\label{rect}
A rectangle with nonempty connected factors is connected. If $U_j$ are
connected affine \'etale charts, a map between constant sheaves on
$\boxtimes_j U_j$ is a single map of sets. The same holds after passing
to their generic points.
\end{lemma}
\begin{proof}
For a set $A$ the constant sheaf on the rectangle site has values
\[
             (X_j)_j\longmapsto
             \operatorname{Map}\bigl(\textstyle\prod_j\pi_0(X_j),A\bigr).
\]
Indeed this is a sheaf separately, by ordinary descent of locally constant
functions. The map from the constant presheaf becomes an isomorphism after
covering each factor by its components. On an empty tuple of components
the value is a singleton. This proves the assertion about sections, hence
also that about maps by considering each element of the source.
A connected chart is normal and integral since $S$ is regular of dimension
one and the chart is \'etale. Its generic fibre is the spectrum of a
finite separable extension of $\Q$, so the same proof applies there.
\end{proof}

\begin{proposition}\label{prod}
The geometric generic tuple gives equivalences
\[
 \Fin_{\rm lc}(\R_J)\simeq \Fin(\Pi^J),\qquad
 \Lat(\R_J)\simeq\Rep_{\Z}(\Pi^J).
\]
On the right all actions are continuous for the discrete topology and
the representations have finite free underlying group.
\end{proposition}
\begin{proof}
We first explain restriction to the generic rectangle. Its site consists of
tuples of finite \'etale $\Q$-schemes. A locally constant object there is
trivialized by a product of finite Galois extensions. Indeed a nonempty
trivializing rectangle can be refined by such a product, which covers by
successive covers in the individual coordinates. Its double intersection
is a disjoint union indexed by the product of the Galois groups. By
Lemma~\ref{rect} descent is exactly an action of this product. Taking larger
extensions identifies the resulting action with a continuous action of
$G_{\Q}^J$, where $G_{\Q}=\Gal(\overline{\Q}/\Q)$. In the lattice case
the stabilizer of a finite basis is open, so the action again has finite image.

Restriction from $S$ to the generic tuple is fully faithful on the objects
in question. To see this, choose a common trivializing cover by connected
rectangles. The maps of the generic restrictions are constant in these
coordinates and extend uniquely on each rectangle. The two extensions on
an overlap agree on every connected component rectangle, since each such
rectangle has nonempty generic fibre. Descent gives the claim.

Fixing geometric generic points in all but one coordinate gives a locally
constant object on $S_{\et}$. For a finite set its generic action factors
through $\Pi$ by the Galois correspondence \cite[Expos\'e V]{SGA1}.
For a lattice, take the orbit of a generic basis. This finite set of frames
extends over every connected trivializing chart as a constant subset of its
frame set. Indeed on the connected generic chart it is a subobject of a
constant discrete set given by an invariant subset of the fibre. Agreement
on overlaps follows as above. The resulting finite locally constant sheaf
of frames shows that the action factors through $\Pi$ also in this case.
Doing this in every coordinate gives factorization through $\Pi^J$.

Conversely, every such action factors through a product of finite quotients.
Use the external product of their connected Galois covers of $S$ and descend
the constant object by the action. Its generic fibre is the prescribed one.
Full faithfulness already proved gives the two equivalences.
\end{proof}

\begin{remark}
This argument uses the separate topology in an essential way. In particular
the product of two connected Galois covers used in the proof is a rectangle.
Taking their fibre product as schemes over $S$ would already identify the
two arithmetic directions.
\end{remark}

\begin{remark}\label{productinput}
The product structure of $\R_J$ is an input of the construction.
It is not derived from data at individual primes. Proposition~\ref{prod}
identifies its finite systems with those of $\Pi^J$ because the site is
defined coordinatewise. All later statements about independent arithmetic
directions depend on this choice, in particular the restriction along
$\Pi^P\to\Pi^Q$ at a collision used in Section~\ref{sec:boundary}. The companion
manuscript \cite{Single} shows that this input cannot be replaced by gluing
copies of $S_{\et}$ along local blocks, that is, products of two local
Galois groups at one prime or at two primes. Every such diagram has a
connected finite cover that does not come from $\Pi\times\Pi$. It does not
exclude other ways of producing $\R_J$.
\end{remark}

\subsection{Partitions and specialization}
Order the partitions of $I$ by $P\le Q$ if each block of $Q$ is contained
in a block of $P$. Write $D$ for the discrete partition. For $P\le Q$
let $d_{PQ}:\R_P\to\R_Q$ repeat each coordinate of $P$ at its daughters.
Thus $d_{PQ}^*$ on a rectangle takes the fibre product over $S$ of the charts
belonging to each parent. On representations it restricts along
$\Pi^P\to\Pi^Q$. These two descriptions follow by applying the projections,
respectively by taking geometric generic fibres.

\begin{definition}\label{def:boundary}
An object of $\D_I$ consists of $F_P\in\R_P$ and arrows
\[
 t_{PQ}:F_P\longrightarrow d_{PQ}^*F_Q,\qquad
 t_{PR}=d_{PQ}^*t_{QR}\circ t_{PQ},\qquad t_{PP}=\id.
\]
Morphisms are families of maps commuting with these arrows.
\end{definition}

The definition may be used on any upper set of partitions. For example,
to add a partition $P$ to an upper set containing all strict refinements,
one specifies an object $Z$ of $\R_P$ and a map
\begin{equation}\label{eq:link}
 Z\longrightarrow L_P F,\qquad
 L_P F=\lim_{Q>P}d_{PQ}^* F_Q .
\end{equation}
The transition in the limit for $Q\le R$ is $d_{PQ}^*t_{QR}$.
This follows immediately from the universal property of a cone.
In particular the order of addition of incomparable partitions is immaterial.

\begin{lemma}
The category $\D_I$ is a Grothendieck topos. Finite limits and arbitrary
colimits are computed componentwise. The restrictions to the entries
are jointly conservative inverse image functors.
\end{lemma}
\begin{proof}
The formulas for limits and colimits follow since the $d_{PQ}^*$ preserve
both types of operations. The category is locally presentable by induction
using the comma description \eqref{eq:link}. Indeed the functor on the
right is accessible, being a finite limit of accessible functors. Here one
uses the accessible comma category theorem \cite{AR} and cocompleteness.
Disjointness of coproducts, universality of colimits and effectiveness of
equivalence relations can all be tested componentwise. Giraud's theorem
now applies. Each restriction is accessible and cocontinuous and hence
has a right adjoint. A componentwise inverse automatically commutes with
the transition arrows.
\end{proof}

\subsection{Local systems}
Write $j^*F=F_D$ and $(f^*A)_P=d_{PD}^*A$ with the canonical isomorphisms
as transitions. The arrows to $D$ define a map
\begin{equation}\label{eq:unit}
                      F\longrightarrow f^*j^*F .
\end{equation}
In fact $j^*\dashv f^*$, as the component at $D$ determines any map into
$f^*A$. Also $j^*f^*=\id$.

\begin{proposition}\label{lc}
Restriction $j^*$ and $f^*$ are quasi-inverse on locally constant objects.
This holds for arbitrary discrete fibres and on any nonempty upper set.
\end{proposition}
\begin{proof}
Choose a family $B^\lambda$ covering the terminal object on which $F$
is constant, with value $A_\lambda$ over $B^\lambda$. Restrict the
trivialization to $P$. Pull its restriction at $Q$ back along
$B^\lambda_P\to d_{PQ}^*B^\lambda_Q$. In the two resulting coordinates
over $B^\lambda_P$, the transition of $F$ is the identity of
$A_\lambda$, by compatibility of the trivialization with specialization.
The $B^\lambda_P$ cover. Thus every $t_{PQ}$ is an isomorphism, and in
particular so is \eqref{eq:unit}. Conversely $f^*$ preserves trivializing
covers and constants. Every nonempty upper set has the same largest element.
\end{proof}

Applied to group objects with their operations, the proof gives the same
assertion for lattices. It respects tensor products and duals since the
comparison is computed by the transition maps themselves. Together with
Proposition~\ref{prod} this proves Theorem~\ref{main}(1).

\begin{example}\label{twoarrows}
Suppose instead that two arrows are allowed in \eqref{intro-arrow}.
Take the constant pair $\{0,1\}$ at both entries and use the identity
and the transposition as arrows. This is locally constant. Indeed take
the object with one closed element and two open elements, the two arrows
selecting respectively the first and the second. It covers the terminal
object. Over its two open elements use the two different trivializations
given by the inverses of the arrows, and over the closed element use the
identity. A global section would be a common value of the two permutations
on some closed label, which is impossible by connectedness. Thus the
separated pair has acquired a new form. Counting the arithmetic directions
on the two entries alone misses this phenomenon.
\end{example}

\section{Recognizing the gluing functor}\label{sec:germs}

We give two ways to recognize \eqref{eq:link}. The first concerns a
subfunctor of a punctured direct image. It singles out the germs generated
by sections on aligned neighbourhoods. The second is a test on the links
between two individual strata.

\subsection{Neighbourhoods}
Fix $P\ne D$ and restrict attention to the partitions $Q\ge P$.
Let $\mathcal U$ be the diagram topos on $Q>P$. Suppose a topos $T$
has an open part $v:T^\circ\hookrightarrow T$, closed complement
$i:T^c\hookrightarrow T$, and maps
\[
 b:T^\circ\longrightarrow\mathcal U,\qquad
 a:T^c\longrightarrow\R_P .
\]
Assume that $T^\circ$ is covered in the sense of joint conservativity
by inverse images from strata $T_Q$, on which $b$ evaluates the $Q$-entry
via $a_Q:T_Q\to\R_Q$. Assume that $a$ and the $a_Q$ have conservative
inverse images. Write
\[
                       H F=a_* i^*v_* b^* F.
\]
Thus a section over $X$ of $HF$ is a map $a^*X\to i^*v_*b^*F$.
It records a germ, and need not be represented by a section on any
specified neighbourhood.

For a rectangle $X=\boxtimes_{B\in P}X_B$ define $X[Q]$ by giving
each daughter of $B$ a copy of $X_B$. These objects form a diagram
$X[>]$ on $Q>P$, with the diagonal transition maps. In particular
$X[Q]$ allows different daughter sections. The maps
$\delta_Q:X\to d_{PQ}^*X[Q]$ repeat one parent section.
Suppose given neighbourhood objects $N(X)$, functorial in the individual
chart maps, with compatible identifications
\[
             i^*N(X)=a^*X,\qquad v^*N(X)=b^*X[>].
\]
The unit for $v^*\dashv v_*$ followed by a map $s:X[>]\to F$
gives a map $h_s:X\to HF$. The same $s$ gives
$\ell_s:X\to L_PF$ by applying it to the diagonals.

\begin{definition}
The \emph{neighbourhood image} $G F\subset HF$ is the joint image
of the $h_s$ for all rectangles $X$ and all $s:X[>]\to F$ in $\mathcal U$.
We say that the neighbourhoods satisfy the specialization condition if,
for any subobject $M\subset N(X)$ with restrictions $a^*M_P$ and
$a_Q^*M_Q$ on the indicated strata, one has
\begin{equation}\label{special}
                   M_P\subset\delta_Q^{-1}d_{PQ}^*M_Q
                   \quad(Q>P).
\end{equation}
Here $M_P\subset X$ and $M_Q\subset X[Q]$ are arithmetic subobjects.
\end{definition}

The restriction to arithmetic maps $s$ matters. Even a function into two
labels on a punctured space might be allowed to vary with the prime
although no such function exists on a connected arithmetic rectangle.

\begin{lemma}\label{chart}
The maps $\ell_s$ jointly cover $L_PF$. If two such maps agree at a
geometric tuple with specified chart sections, then, after refining the
two parent charts around that tuple, the two maps on daughter diagrams agree.
\end{lemma}
\begin{proof}
We recall the chart argument. The separate site is coherent, with finite
coverings and finite limits on its affine basis. Its points given by tuples
of geometric points compute stalks by the filtered system of pointed
rectangles. They suffice to test coverings. Indeed the product topos
classifies tuples of points in any test topos, and the enough points
theorem for coherent topoi \cite[Expos\'e VI]{SGA} applies.

At a tuple $x$, a section of the finite limit is a compatible family of
germs at the repeated tuples $x_Q$. Represent each by a section on
a pointed daughter rectangle. For each parent take the fibre product of
all its pointed daughter charts over $S$. This gives one parent chart
and a map from each of its copies to the required daughter chart.
For each relation $Q<R$ the two sections on the $Q$-rectangle, with
values in $d_{QR}^* F_R$, agree at the pointed tuple. Shrink that
rectangle to witness the equality and again take the product of the
pointed refinements over each parent. There are finitely many relations.
The resulting sections give a map of diagrams $s$. For the equality
assertion first take a common pointed parent refinement and perform the
same procedure for the finitely many equalities at $Q$. This also
explains why the construction uses a copy of the chart for each daughter.
\end{proof}

\begin{theorem}\label{image}
Under \eqref{special} there is a natural isomorphism
$GF\simeq L_PF$ taking $h_s$ (with codomain its joint image) to $\ell_s$.
In particular the neighbourhood image is left exact and accessible.
\end{theorem}
\begin{proof}
Map the coproduct of the $X$ indexed by $(X,s)$ to both objects.
Both maps are epimorphisms. By Lemma~\ref{chart} and functoriality of
$N$, equality on the limit side implies equality on the germ side,
locally on the domain of any two chart sections.

For the converse, work over a common parent rectangle and write $s,t$
for the two maps there. Consider the equalizer $M$ of the two maps
\[
                     N(X)\rightrightarrows v_*b^* F
\]
adjoint to $b^*s,b^*t$. If $h_s=h_t$ over $X$, adjunction gives
$i^*M=a^*X$. At every finer entry the equalizer is the pullback of
$\operatorname{Eq}(s_Q,t_Q)$. Condition \eqref{special} now gives
$\ell_s=\ell_t$. For an equality on a subobject of the product of two
charts, cover it by rectangles mapping to that product. Locally the maps
to the charts are represented by ordinary chart maps, by sheafification.
The preceding argument applies on each such refinement.

Thus the two epimorphisms have the same kernel pair. Effective descent
for this equivalence relation gives the asserted isomorphism. Its
naturality follows by postcomposition on the generating maps.
\end{proof}

\begin{remark}
One can check \eqref{special} one split at a time if the same implication
is available with every intermediate parent and the neighbourhoods restrict
to the corresponding daughter neighbourhoods. Iterating then repeats the
original diagonal. The theorem isolates an implication to be proved on a
proposed geometric space. We use Definition~\ref{def:boundary} directly
in the construction below.
\end{remark}

\subsection{A test on a single link}
Let $d:\R_P\to\R_Q$ be a repetition. Suppose
$K:\R_Q\to\R_P$ preserves finite limits and is equipped with a natural
map $\rho:K\to d^*$. A typical source of $\rho$ is evaluation of a germ
on one chosen branch. We state explicitly what is needed from this map.

\begin{proposition}\label{binary}
Suppose $\rho_X$ is epic for each affine rectangle $X$, and $\rho_2$
is an isomorphism for the constant two-element object. Suppose further
that $K$ preserves small coproducts and takes epimorphisms to epimorphisms.
Then $\rho$ is an isomorphism on every sheaf.
\end{proposition}
\begin{proof}
The diagonal of an affine rectangle is complemented. In one coordinate
this follows because an affine \'etale chart over $S$ is separated and
unramified. Take the intersection of the finitely many resulting clopen
conditions. Let $\chi:X\times X\to 2$ classify equality. Its fibre over
true is the diagonal. Applying $K$ and using naturality of $\rho$ on
$\chi$ shows that two sections of $KX$ with the same image are equal.
Indeed their equality test is true after $\rho_2$, hence already true
before it. This proves the claim on rectangles and thus on coproducts
of rectangles.

Choose an epimorphism $B\to F$ from such a coproduct and another
$C\to B\times_F B$. Both functors take
$C\rightrightarrows B\to F$ to a coequalizer diagram. To see this,
the image of the pair is the full kernel pair by left exactness and
the epimorphism hypothesis. Effectiveness gives the coequalizer.
The isomorphisms on $C$ and $B$ therefore induce one on $F$.
\end{proof}

In this test one may replace preservation of coproducts by the assertion
that $\rho$ is an isomorphism on the two chart sums used in each
presentation. The proof uses no passage through a general filtered limit.
The binary test alone controls equality on a chart. The lifting of sections
through a presentation is a separate issue.

\subsection{A second failure of descent}
Here is an elementary model for the difference between all germs and
arithmetic germs. In the two-leg case let $A$ be a set of primes with
at least two elements and use the functor
\[
                 F\longmapsto\prod_{p\in A}\Delta^*F
\]
in place of $\Delta^*$. A map into this product is a family of
specializations. The diagonal subfunctor requires a single specialization.
Take the constant rank-one lattice on each entry, with transition $-1$
at one prime and $+1$ at every other prime. It is locally free. Indeed
the object with one closed element and two open signs, the closed element
mapping to the prescribed sign at each prime, is a cover. Trivialize
over an open sign by multiplying by that sign. These coordinates agree
with the closed trivialization on every branch.

This lattice has trivial square. It is not pulled back from the separated
entry, since a change of basis at either entry is a single sign by
Lemma~\ref{rect}. Consequently even a comparison restricted to line
bundles could fail if the arithmetic uniformity in the gluing rule were
dropped.

\section{Marked perfectoid spaces}\label{sec:site}

We now construct the second part of the model. The two uses of a mark
are quite different. It gives a map to the arithmetic site by integral
evaluation and an effective Cartier divisor by Fontaine's map. The former
is unchanged by translating the mark, while the latter is translated.

\subsection{The site}
Fix a map $\lambda:I\to\{p\text{ prime}:p\ne23\}$ and write
$B=\im\lambda$. For $p\in B$ take a characteristic $p$ affinoid
perfectoid space
\[
                        X_p=\Spa(R_p,R_p^+).
\]
For every $i$ above $p$ choose an untilt $X_i^\sharp$ over $\Q_p$ and
an identification of its tilt with $X_p$. We call the pair a mark $d_i$.
No quotient by Frobenius is taken. Morphisms preserve the marks by
pullback. Work on a small basis in a larger universe, with the topology
generated by affinoid $v$-covers in one block at a time. Denote the topos
of the disjoint union of these sites, over all $\lambda$, by $\T_I$.

We recall the facts about this site used below. On the slice at a marked
object a morphism of tilts induces the pullback of each chosen untilt.
Thus in one block the slice is the ordinary affinoid perfectoid slice,
also identified by tilting with the slice at any of the chosen untilts.
This uses the classification of untilts by primitive ideals and its
base change property \cite[Section~3]{Dia}. In particular the integral structure
rings in either characteristic are sheaves by \cite[Theorem 8.7]{Dia}.
The block rings below are first formed on the single block site and
then pulled back by the projection. A formula for their sections in one
block is always interpreted this way. For example clopen decompositions
in a different block can produce additional sections after sheafification.

\begin{lemma}\label{fields}
In one block every object has a $v$-cover by a space of the form
\[
  \Spa(H,H^+),\qquad H^+=\prod_{\alpha} C_\alpha^+,\qquad
  H=H^+[1/t],
\]
where $C_\alpha$ are algebraically closed perfectoid fields and
$C_\alpha^+$ are open bounded valuation subrings. The element $t$
is the image of a fixed topologically nilpotent unit of $R_p$ in $R_p^+$.
For each mark the integral untilt of this cover is the product of the
integral untilts of the coordinate fields.
\end{lemma}
\begin{proof}
For each point of $X_p$ take the completed algebraic closure of its
completed residue field, with the rank-one topology. Extend the residual
valuation of the given point to the algebraic residue extension and take
its inverse image in the rank-one valuation ring. This yields $C_\alpha^+$
and a lift of the given point, including when its valuation has higher
rank.

Give $H^+$ the $t$-adic topology. It is complete by coordinatewise
completeness and passage to the inverse limit modulo $t^n$. Frobenius is
bijective. The ring is integrally closed in $H$ by the valuation criterion
in each coordinate. Every power-bounded element has coordinates in
$\prod C_\alpha^\circ\subset t^{-1}H^+$, so $H$ is uniform and perfectoid.
The map to $X_p$ is surjective by the chosen lifts and is a $v$-cover
by the quasi-compact open criterion \cite[Definition 8.1]{Dia}.
Indeed rational opens pull back to rational opens and any quasi-compact
open is a finite union of these.

Witt vectors commute with products. A generator for the primitive ideal
of a mark pulls back to a generator in each coordinate. Quotienting the
product by this element gives the product of the quotients, proving the
last assertion by the integral description of untilts.
\end{proof}

In particular the construction can be applied again on any affinoid
refinement of an overlap. One does not need to choose splittings of
arbitrary $v$-covers of the product.

\subsection{Arithmetic evaluation}
An affine \'etale chart $U$ over $S$ gives at the $i$-th mark the sheaf
of solutions
\[
                         U(R_i^{\sharp+}).
\]
Here $R_i^{\sharp+}$ denotes the integral ring of the untilt, so that
$23$ is a unit. This is a sheaf by finite presentation and descent of
the integral ring. The functor preserves finite limits. It takes an
\'etale covering to a jointly epimorphic family. In fact, after
Lemma~\ref{fields} each coordinate is a strictly henselian valuation ring
of an algebraically closed field. Over its closed point choose a lift
to a member of the cover. Henselianity lifts the section over the ring.
A finite subcover suffices, and grouping the coordinates by the chosen
member gives a finite clopen decomposition of the product. On each part
the sections combine since the charts are affine. This proves the claim.

The resulting inverse images define a morphism of topoi
\[
                          a:\T_I\longrightarrow\R_I .
\]
Equivalently one extends the solution functor on rectangles by colimits,
using the finite-limit and covering criteria for a morphism of sites.
For a finite \'etale torsor the construction is just the torsor of
integral evaluations. It is essential that one takes solutions in the
integral ring. A chart obtained by inverting $p$ has no section in a
nonzero integral valuation ring above $p$, although it has one in its
fraction field.

\subsection{Cartier divisors}
Let $A_p=W(R_p^+)$ and write $\ph$ for Witt Frobenius. Fontaine's
surjection at $d_i$ and its translates are denoted by
\[
 \theta_i:A_p\longrightarrow R_i^{\sharp+},\qquad
 \theta_{i,n}=\theta_i\ph^{-n},\qquad I_{i,n}=\ker\theta_{i,n}.
\]
Thus $I_{i,n}=\ph^n I_{i,0}$. Our convention for the translated mark
$\ph^n d_i$ is fixed by this equation. Translating the identification
of the tilt leaves the underlying untilt in place, giving canonical
identifications of the arithmetic evaluations. They compose by addition.

Write $\A=\prod_{p\in B} A_p$ on the component indexed by $\lambda$.
Extend $I_{i,n}$ to an ideal $\Id_{i,n}$ of $\A$ by putting the unit
ideal in the other factors. Write $\Id_i=\Id_{i,0}$. Locally a generator
of $I_{i,0}$ reduces modulo $p$ to a topologically nilpotent unit of
$R_p$ lying in $R_p^+$. It is a non-zero-divisor in $R_p^+$.
Successive reduction modulo $p$ and $p$-adic separatedness show that the
Witt generator is regular. This argument persists under pullback.
In particular $\Id_{i,n}$ is invertible, including when several of the
ideals coincide.

\subsection{A primitive of the shift}
We seek a line $K$ with $\ph K=I_{i,0}K$. The choice of an integral
line, including its embedding in the ring, is relevant to the Hom
calculation below. On a cover choose a compatible system
$(1,\zeta_p,\zeta_{p^2},\ldots)$ of primitive roots in the untilt at $i$.
Such a cover exists by Lemma~\ref{fields}. Let $\epsilon$ be the
corresponding tilt element and put
\[
        \mu=[\epsilon]-1,\qquad \nu=\ph^{-1}\mu,\qquad
        \xi=\sum_{a=0}^{p-1}[\epsilon^{1/p}]^a .
\]
The usual cyclotomic formula \cite[Section~3]{BMS} gives
\begin{equation}\label{cyclo}
                  \ph(\nu)=\xi\nu,\qquad I_{i,0}=(\xi).
\end{equation}
For clarity, $\theta_i([\epsilon^{1/p}])=\zeta_p$, and modulo $p$
the sum is $(\epsilon^{1/p}-1)^{p-1}$. On an algebraically closed
field its valuation in the tilt equals that of the element defining
the untilt modulo $p$, by the valuation of $\zeta_{p^r}-1$.
Equivalently one may use the primitive generator criterion of
\cite[Section~3]{Dia}. On the product cover the equality of ideals holds
coordinatewise.

\begin{lemma}\label{tail}
The ideals $(\nu)$ descend to an invertible ideal $K_{i,0}$ independent
of the roots. The ideals $K_{i,n}=\ph^n K_{i,0}$ satisfy
\[
                       K_{i,n+1}=I_{i,n} K_{i,n}.
\]
All these identities commute with change of marked test.
\end{lemma}
\begin{proof}
It suffices to compare two choices on product covers of their overlap.
At a field the two compatible systems differ by an exponent
$a\in\Z_p^\times$. If $\nu'$ denotes the second element, then
\[
              \nu'=\nu\sum_{k\ge1}\binom{a}{k}\nu^{k-1}.
\]
The series is taken in the weak Witt topology, that is, in the topology
of the finite Witt coordinates. To verify the identity, first take
nonnegative integer exponents tending to $a$. Modulo $p^r$, writing
$\nu=[\bar\nu]+pz$ shows that in $\nu^N$ each surviving term is divisible
by $[\bar\nu]^{N-r+1}$ for $N\ge r$. As $\bar\nu$ is topologically
nilpotent, the tail tends to zero uniformly in the integer exponent in
every fixed truncation. The tilt elements for these exponents converge
by compatibility of the roots, which proves the displayed formula.
The factor multiplying $\nu$ is a unit, since its reduction in the
residue field is the reduction of $a$. The element $\nu$ is regular by
reduction modulo $p$.

These unit factors assemble in the product of Witt rings, even when
$a$ varies with the coordinate. They are unique by regularity and
therefore agree on further overlaps. Sheaf descent gives the asserted
ideal. The recurrence follows from \eqref{cyclo}, also after every
translation. A pulled back primitive system is again primitive, proving
functoriality.
\end{proof}

Extend $K_{i,n}$ to $\K_{i,n}$ on all factors as for $\Id_{i,n}$ and
put $\K_i=\K_{i,0}$. We will use the common localization
\begin{equation}\label{loc}
         \E=\A_{\Q}\bigl[1/\K_{i,n}\mid i\in I,\ n\in\Z\bigr].
\end{equation}
Inverting an invertible ideal means inverting any local generator. The
result is independent of the choices, and each $\Id_{i,n}$ becomes the
unit ideal by Lemma~\ref{tail}. All denominators are regular. Indeed
nonzero integers are regular on each Witt block, and finite products of
regular elements are regular. Consequently $\A\to\E$ is injective, also
after tensoring with a locally free module. This is a localization of
sheaves. Its sections need not be all tuples of fractions on a product
of fields.

\begin{remark}\label{shiftremark}
There are two distinct uses of Frobenius here. Raising the tilt
identification of one mark by one step translates just the corresponding
ideals. If all marks are translated simultaneously, Witt Frobenius on
each block carries every old ideal to its new position. In particular
the simultaneous translation of any tensor product of the displayed
ideals agrees with scalar extension along this Frobenius, using
$x\otimes y\mapsto x\ph(y)$ on a translated factor.
\end{remark}

\section{Integral evaluations and collision loci}\label{sec:incidence}

We now verify the neighbourhood criterion of Section~\ref{sec:germs}
for the marked site. We regard two marks as incident if they lie in
the same Frobenius orbit in a geometric fibre. This convention is
invariant under translating any mark. It differs from equality of
the chosen lifts. All the sheaves and integral ideals in this argument
are still on the site \emph{before} quotienting the lifts.

\subsection{Integral chart solutions}
We need to compare two maps from the marked site to $E$ on part of
the base. For a common prime $p$ and a chart $U$ there are natural maps
\begin{equation}\label{eq:wittcharts}
           U(W(R_p^+))\longrightarrow U(R_i^{\sharp+})
                         \qquad(\lambda(i)=p).
\end{equation}
As before we form these sheaves in their own block. The domain
is a sheaf since the Witt functor is given by coordinates with
polynomial operations and limits of its finite truncations.

\begin{lemma}\label{liftcharts}
The maps \eqref{eq:wittcharts} are isomorphisms of sheaves. They
are functorial in the chart. If the mark is translated by $n$,
the inverse lift of an unchanged integral solution changes by
$\ph^n$.
\end{lemma}
\begin{proof}
It suffices to check bijectivity on the covers of
Lemma~\ref{fields} and their refinements of the same form. Indeed
injectivity can be tested after covering any object. Once injectivity
is known, local preimages agree on overlaps and thus glue.
On a product an affine chart is evaluated coordinate by coordinate.
In one coordinate write $V=C^+$ for the valuation ring in the tilt.
The ring $W(V)$ is local. It is henselian, since $V$ is a henselian
valuation ring of an algebraically closed field and $W(V)$ is complete
for $(p)$ with this quotient. The final residue field is separably
closed. The integral untilt quotient is also strictly henselian and
has the same residue field since the primitive ideal is contained in the
maximal ideal. Reduction from either ring to this field is bijective
on sections of an affine \'etale chart over $S$. This is the unique
lifting of a specified residual point over a henselian local ring
\cite[Tag 08HQ]{Stacks}. Both maps to the field agree, proving
bijectivity. The last assertion follows from
$\theta_{i,n}\ph^n=\theta_i$ and uniqueness.
\end{proof}

For two marks over $p$ and an integer $n$ we can therefore compare
solutions by lifting at the first mark, applying $\ph^n$, and reducing
at the second. Denote the comparison by $\tau_{ij}(n)$, with the
chart suppressed. It is an isomorphism of the two chart functors.
For three labels over $p$ it satisfies
\begin{equation}\label{tau}
       \tau_{jk}(m)\tau_{ij}(n)=\tau_{ik}(n+m),\qquad
       \tau_{ii}(0)=\id .
\end{equation}
We will use this comparison only where the corresponding exponent
is appropriate. On a field with finite residue data the different
powers can act differently, so this qualification is essential.

\subsection{Separation as an open of the topos}
For labels at different primes set $U_{ij}=1$. In a common block
let $U_{ij}$ be the subterminal condition that no geometric field
over the test satisfies
\begin{equation}\label{align}
                              \ph^n I_i=I_j
\end{equation}
for any $n\in\Z$, writing $I_i=I_{i,0}$. A geometric field here is
an algebraically closed affinoid field with its chosen open valuation
subring. We spell out the local properties of this condition.
They ensure that the logical unions below are sheaf unions, even for
objects with many geometric fibres.

\begin{lemma}\label{candidates}
In each block there is a finite rational covering on which each pair
has at most one possible exponent in \eqref{align}. On such a chart
the nonvanishing locus of the translated equation in the target
untilt is covered by rational domains of separation. Separation is
local for the specified topology.
\end{lemma}
\begin{proof}
Choose primitive generators and write $u_i,u_j$ for their reductions
modulo $p$. These are topologically nilpotent units of the Tate ring.
At a rank-one point an equality of ideals implies equality of the
principal ideals of the reductions in the valuation ring. Hence
\begin{equation}\label{ratio}
                    \frac{\log|u_j|}{\log|u_i|}=p^n .
\end{equation}
The quotient is independent of the normalization of the absolute
value. Some power of $u_i$ is divisible by $u_j$ in the plus ring,
and conversely, since the powers tend to zero and the plus ring is open.
These two comparisons give a compact interval inside $(0,\infty)$
containing the ratio at all points.

Cover this interval by interiors of finitely many closed intervals
with positive rational endpoints, each containing at most one power
of $p$. After clearing exponents the weak bounds on the ratio are
rational inequalities between powers of units. The resulting rational
domains cover also the higher-rank points since strict inequalities
at a rank-one coarsening remain strict on its refinements. Take a
common refinement for the finite set of pairs.

For the remaining candidate $n$ let $a$ be the reduction under
$\theta_j$ of a generator of $\ph^n I_i$. At a geometric point
$a=0$ gives inclusion of primitive ideals. After inverting $p$ the
quotients are fields, and before inverting $p$ both ideals are
$p$-saturated. Thus inclusion implies equality. This test is preserved
and reflected by extensions of geometric fields, and is unchanged
under coarsening the valuation to rank one. If $a$ is nonzero at a
point, its rank-one absolute value is strictly greater than $|p|^l$
for some $l>0$. The rational domain $|a|\ge |p|^l$ of the target
untilt contains this point and forces nonvanishing. Transport the
domain back by tilting. These tests are preserved under pullback.
A $v$-cover lifts points, so failure of separation is detected on a
member of any covering family. This proves descent.
\end{proof}

For a fixed finite list of pairs, suppose there is no geometric
tuple on which all the indicated incidences occur. In a product of
blocks geometric choices in distinct blocks can be made independently.
If no pair is separated just by the prime pattern, some block therefore
has no simultaneous solution. On the candidate charts in that block
the rational domains of the preceding lemma, one pair at a time,
cover. By quasi-compactness take a finite subcover. We obtain the
following implication.
\begin{equation}\label{joint}
 \text{no simultaneous realization of the pairs}
      \quad\Longrightarrow\quad \bigvee_{(i,j)} U_{ij}=1
\end{equation}
on the test. The statement also applies to an empty block, where
the empty covering is allowed. In particular transitivity of orbit
incidence gives the sheaf inequality
\[
                        U_{ik}\le U_{ij}\vee U_{jk}.
\]

\subsection{Alignment on the closed complement}
Let $C_{ij}$ denote the closed subtopos complementary to $U_{ij}$.
On a candidate domain having exponent $n$, restrict $\tau_{ij}(n)$
to $C_{ij}$. Two such domains with different exponents have separated
intersection, by uniqueness in \eqref{ratio}. Their restrictions
therefore agree on the closed complement. Domains without candidates
also have empty closed restriction. We have constructed a canonical
isomorphism of the two inverse images on $C_{ij}$, first on charts
and then on all sheaves by the presentation by charts.

On the joint collision of three labels these isomorphisms compose.
Indeed if the candidate exponents fail to add, no joint realization
is possible. The intersection with the three closed conditions is
zero by \eqref{joint}. Else use \eqref{tau}. This also proves
invariance under reversing a pair. Consequently on any simultaneous
closed collision we may identify all labels in a common orbit,
independently of representative.

For a chart $X$ and a pair of its sections in the two slots, agreement
on the closed complement defines a subobject of their product.
Concretely it is the inverse image of the closed graph under the
restriction unit to the closed direct image. It has full restriction
on $U_{ij}$ and is the graph on $C_{ij}$. On an exponent chart this
condition is the union of $U_{ij}$ with equality under
$\tau_{ij}(n)$. To check the formula restrict to the open and to
its closed complement. The two inverse images are jointly conservative
on subobjects. This reasoning will also show that all such graphs
pull back correctly when the separation opens and closed comparisons
pull back correctly.

\subsection{Exact strata}
For a partition $P$ put
\[
 O_P=\bigwedge_{\substack{i,j\text{ in distinct}\\
                         \text{blocks of }P}} U_{ij},
 \qquad V_P=\bigvee_{Q>P} O_Q .
\]
An empty intersection is the terminal open. Write $T_P$ for the
closed complement of $V_P$ in $O_P$. In $O_P$ the open $V_P$ is
the union of the separations of pairs within a single block of $P$.
Indeed the inclusion from left to right follows from the definition.
For the converse, work over a test on which a within-block separation
holds. Each geometric tuple determines its partition into orbits,
a strict refinement of $P$. The finitely many required separations
for this partition hold on a product of rational neighbourhoods of
the tuple by Lemma~\ref{candidates}. To pass to a covering in the
separate topology one can work block by block. In each prime block
cover by the rational neighbourhoods specifying the separated pairs
of its own orbit partition, then take a finite subcover. Taking
their products is a finite tree of separate covers. On each leaf the
separations include those of a strict refinement.

It follows that in $T_P$ the evaluations factor, with the isomorphisms
just constructed, through a map with one slot per block
\[
                       a_P:T_P\longrightarrow\R_P .
\]
Here and below a closed complement is a closed subtopos. We have
not described it as the site of tests for which some equation holds
identically. The distinction will enter the proof of specialization.

\section{Arithmetic detection on geometric tests}\label{sec:detect}

\subsection{Closed tuples}
For use with arbitrary coefficient objects we record a variant of
point detection that avoids any finiteness hypothesis on the sheaf.
On a rectangle of charts we call a tuple closed if every entry
is a geometric point above a closed prime. The primes are allowed
to coincide.

\begin{lemma}\label{detect}
Membership in a subobject on the rectangle site can be tested at
closed tuples, in arbitrary contexts. In particular closed tuples
are jointly conservative.
\end{lemma}
\begin{proof}
Pull back the subobject along a section over a rectangle $X$. Its
membership sieve consists of maps on which this section belongs to
the subobject. Suppose the sieve contains a pointed refinement at
every closed tuple. For one factor the images of the neighbourhoods
are open and contain every closed point. Their complement is empty
by Jacobsonness. Extract a finite subcover.

For more factors fix a geometric closed point of the first chart.
On the remaining rectangle take the sieve of maps for which some
pointed first-coordinate refinement makes the combined map belong
to the given sieve. The hypothesis passes to this sieve. By induction
it contains a finite covering tree of the remaining factors. Take
the fibre product over the first chart of the finitely many pointed
first-coordinate neighbourhoods used at its leaves. There is a
common point over the original geometric point. This one refinement
works at every leaf. Varying the first geometric point and applying
the one-variable argument gives a finite first cover, to which we
attach the corresponding trees. Thus the original sieve covers.
This proves membership. Apply it also to equalizers and images to
test isomorphisms.
\end{proof}

\subsection{Field witnesses}
Fix a closed tuple for $\R_P$. For each occurring $p$ choose an
algebraically closed perfectoid field $C$ of characteristic $p$
with rank-one valuation, containing a topologically nilpotent
nonzero $t$. For example take a completed algebraic closure of
$\F_p((t))$. For the blocks of $P$ at $p$ choose distinct positive
integers $n_B$ prime to $p$. Give all labels in $B$ the same primitive
equation
\begin{equation}\label{distinct}
                         [t^{n_B}]-p .
\end{equation}
This is an analytic mixed-characteristic untilt. Its reduction
modulo $p$ is a topologically nilpotent Tate unit and its next Witt
coefficient is a unit. The quotient has $p=[t^{n_B}]$, invertible
in the Tate ring. Two different blocks cannot be translates since
$n_{B'}/n_B$ is not a power of $p$. Thus the resulting test belongs
to $O_P$ and its slice has empty intersection with $V_P$.

\begin{lemma}\label{witness}
Each $a_P^*$ is conservative. More precisely, for every closed
tuple one can choose a test as in \eqref{distinct} on whose slice
$a_P^*$ is naturally the constant-object functor applied to that
tuple's stalk functor.
\end{lemma}
\begin{proof}
Choose for each block an embedding of the algebraic closure of its
residue field of definition into the residue field of the chosen
geometric field. One can choose these embeddings separately even
when several blocks use the same prime. Each affine \'etale chart
has finite geometric fibre. Its elements lift uniquely to integral
sections at the corresponding mark by Lemma~\ref{liftcharts}.

These sections give a constant sheaf of solutions on the entire
slice. To check this, pass to product covers below the field test.
At any coordinate all residual solutions are the base changes of
the original list, since the finite geometric fibre is already split.
Distinct solutions stay distinct. A choice at every coordinate
partitions the product into finitely many clopen subproducts, one
for each possible label. This gives local surjectivity of the map
from the constant sheaf. Injectivity follows on the same covers
by distinctness. If the list is empty, the solution object is initial
on the slice. The description is natural in morphisms of charts and
uses only one prime block at a time. Pull back by the projections
and take the finite products for rectangles.

Both inverse images and the constant-object functor preserve colimits.
Presenting a sheaf as a colimit of the associated basis objects extends
the calculation to it. The slice of our test is nondegenerate since no
covering tree of a nonempty tuple consists entirely of empty leaves.
Constants on a nondegenerate topos reflect isomorphisms of sets.
Lemma~\ref{detect} now proves conservativity.
\end{proof}

\begin{remark}
This construction does not say that the fibre over a fixed prime
admits independent automorphisms of one common residue field.
Independence in Lemma~\ref{witness} is the ability to identify each
chart fibre with its own geometric fibre, with its own chosen point.
The representation-theoretic product in Proposition~\ref{prod}
was obtained by descent on the separate arithmetic site.
\end{remark}

\subsection{Aligned neighbourhoods}
Fix $P$ and a rectangle $X=\boxtimes_{B\in P} X_B$. In $O_P$
start with one solution of $X_B$ in every slot of $B$. For every
pair in that block impose agreement on its closed collision by the
graph construction above. Denote this finite intersection by $N_P(X)$.
On $T_P$ all solutions in a block are thereby identified. On $T_Q$
for $Q\ge P$ exactly those in a common daughter are identified.
Hence
\begin{equation}\label{aligned}
           N_P(X)|_{T_Q}=a_Q^* X[Q],\qquad Q\ge P .
\end{equation}
For $Q=P$ the right side is $a_P^* X$. Notice that the whole object
has been defined as a subobject on $O_P$, with its map to the product
of the slot charts. Entrywise descriptions alone would not have
specified its gluing.

\section{Specialization by splitting a mark}\label{sec:disc}

We prove the implication \eqref{special} for the neighbourhoods just
defined. Its proof has two parts. A closed membership statement gives
a covering disjunction, and quasi-compactness of the covering pieces
allows us to evaluate the disjunction at a nearby, separated test.
Both parts are needed. Membership of a single geometric centre in
a subobject would give no such disjunction.

\subsection{Two facts on covers}
An elementary cover of an affinoid in one block has a finite affinoid
subcover in the $v$-topology \cite[Definition 8.1]{Dia}. Pullbacks can
be made on affinoid refinements. To recall why relative affinoid
products suffice, choose a topologically nilpotent unit $t$ in the
plus ring of the common nonempty tilt base. Sending $T$ to $t$ defines
a map from
\[
                  K=\widehat{\bigcup_{n\ge0}\F_p((T^{1/p^n}))}
\]
by perfection, integral closedness of the plus ring and completeness.
This makes the diagram a diagram over a common perfectoid field.
Use the relative affinoid product construction of
\cite[Proposition 6.18]{Perf}. A cone over the original base
already respects this field. The untilts on the slice pull back
uniquely. Thus any sieve containing a finite tree of separate
affinoid covers retains this property on pullback. Grafting proves
transitivity, so such trees form a basis for the topology.

We will use the following elementary estimate. Let $Y$ be an
affinoid perfectoid space with a topologically nilpotent unit $t$,
and $z$ an integral function nonzero at every geometric point of
$Y$. There is an integer $l$ such that
\begin{equation}\label{lower}
                         |z|\ge |t|^l
\end{equation}
on all of $Y$. Indeed the corresponding rational domains for
increasing $l$ cover by the strict inequality at each rank-one
coarsening first. Quasi-compactness gives a finite subcover.
The same reasoning applies on an affinoid mapping to a disc,
with $z$ the pullback of its parameter. A finite list of nonempty
affinoids permits a common $l$. We use no such uniform estimate
on an entire punctured disc.

\subsection{The family}
Suppose $Q$ is obtained from $P$ by splitting a block $B$ into
$B_0,B_1$. Work at a closed tuple of $P$ with the witnesses of
\eqref{distinct}. In the prime block of $B$ retain the field $C$
and pass to the perfected closed disc with parameter $Z$ of radius
$|t|^l$, where $l>n_B$. One may take the affinoid algebra
\[
                    C\langle (Z/t^l)^{1/p^\infty}\rangle
\]
with its power-bounded subring. The roots are taken in characteristic
$p$. All other prime blocks stay fixed. For the labels of $B_1$
replace the primitive element by
\begin{equation}\label{perturb}
                      [t^{n_B}]+[Z]-p .
\end{equation}
The remaining equations are unchanged.

\begin{lemma}\label{splitdisc}
The resulting test lies in $O_P$. At the central field it has the
given $P$-pattern. At every geometric field with $Z\ne0$ it has
the $Q$-pattern. Where the daughters align the comparison exponent
is zero.
\end{lemma}
\begin{proof}
The first Witt coordinate of \eqref{perturb} is
$t^{n_B}+Z=t^{n_B}(1+Z/t^{n_B})$, a topologically nilpotent Tate
unit. The next coefficient is a unit, since the correction in adding
the two Teichm\"uller terms is topologically nilpotent and the
coefficient from $-p$ is a unit. Equivalently modulo the ideal of
topologically nilpotent elements in the first two Witt coordinates
the expression reduces to $-p$. It defines a primitive untilt.
For clarity about analyticity, write the generator as
$[t^{n_B}+Z]+p b$ for a Witt unit $b$. In the quotient $p$ is a
unit times this Teichm\"uller element and becomes a unit on the
Tate space.

At every rank-one point the norm of the reduction is $|t|^{n_B}$.
Thus \eqref{ratio} still excludes all other parents and excludes
nonzero exponents between the daughters. Evaluating \eqref{perturb}
in the fixed untilt of $B_0$ gives the image of $[Z]$. This is
nonzero for $Z\ne0$ by the multiplicative norm identity for the
sharp map at a field. At zero the two elements are equal.
\end{proof}

A choice of chart solution on the original parental field gives a
section throughout the family. Lift it to the Witt ring of the field
by Lemma~\ref{liftcharts}, extend to the disc, and reduce at each
of the new untilts. Within a daughter the sections agree. Between
the two daughters the two lifts are the same and any alignment uses
exponent zero. Thus we obtain an actual section of $N_P(X)$ on
the family. At a positive-radius field its daughter labels are the
repetitions of the chosen residual labels. In making this assertion
we use the field embeddings induced by the constant field on the
disc, in all the daughter fibres.

\subsection{The propagation argument}
Let $M\subset N_P(X)$ have the restrictions $a_R^*M_R$ of arithmetic
subobjects $M_R\subset X[R]$ on every exact piece $R\ge P$.

\begin{proposition}\label{propagate}
For every $R\ge P$ the diagonal $\delta_R$ carries $M_P$ into
$d_{PR}^* M_R$.
\end{proposition}
\begin{proof}
First take the single split above. By Lemma~\ref{detect} it suffices
to work at a closed tuple and with specified parent labels belonging
to $M_P$. Choose the field witnesses and lift the labels to the
family of Lemma~\ref{splitdisc}. We explain carefully why the
resulting section $s$ belongs to $M$ on the closed restriction of
the family.

The chosen germ in $M_P$ admits a pointed parent rectangle $Y$
mapping into $M_P$ over $X$. After refinement its maps to $X$
are represented by chart maps. Lift the corresponding points of $Y$
first and use their images as the sections of $X$. By uniqueness
of the Witt lifts these are the same chosen sections. On the
closed restriction all the daughter sections agree under the
specified comparison. They therefore give a section of $a_P^*Y$
there. Its image belongs to $a_P^*M_P$, as required. This argument
uses a factorization of the entire closed section, not just its
value at zero.

For a subterminal $V$ the closed complement has local operator
$W\mapsto V\vee W$ on truth values, also in every slice.
Consequently the section on the whole disc satisfies
\[
                         (s\in M)\ \vee\ V_P .
\]
Choose a finite covering tree witnessing this union. On a nonempty
leaf witnessing $V_P$ the disc parameter has no geometric zero.
Indeed the other labels within each parent have been repeated
literally, and at zero all the original parents are still intact.
A geometric zero in the active block could be combined with any
geometric choices in the other nonempty blocks. Thus \eqref{lower}
gives one lower bound for all leaves of this kind. If there are no
such leaves the following choice is arbitrary.

Take a positive radius strictly below the bound and at most the
radius of the disc. For example evaluate $Z$ at $t^m$ for $m$
sufficiently large. The resulting tuple lies on the exact $Q$-piece.
After pullback every separation leaf is empty. The other leaves
cover and witness $s\in M$, hence this membership holds at the
chosen tuple by descent. On that field slice the arithmetic
coefficient functor is the constant stalk functor as in
Lemma~\ref{witness}. The same proof applies to the perturbed fields
because their chart solutions have the same residual description.
We conclude membership at the repeated arithmetic tuple of $Q$.

For a further split restrict the original neighbourhood to $O_Q$.
The cross-daughter conditions are now vacuous, so this restriction
is $N_Q(X[Q])$. Repeat the proof with fresh witnesses for the new
parent tuple. Every refinement is obtained by finitely many binary
splits, and the diagonal maps compose. This proves the proposition.
\end{proof}

\begin{remark}
Two uniformity assertions have deliberately been avoided. We did not
extend arbitrary sections from a central geometric point to an entire
disc. We lifted only the finitely presented chart sections witnessing
the arithmetic membership. Nor did we assume that one geometric
fibre met all relevant covering pieces. The lower bound excluded a
finite list of pieces before the final field was chosen.
\end{remark}

\section{Construction by successive attachments}\label{sec:assemble}

We explain how the preceding calculation produces a geometric morphism
to the diagram topos. This includes compatibility of the comparison
on sheaves, since equality of the entries of two objects does not
in general determine the arrows between them.

\subsection{The inductive construction}
For an upper set $B$ of partitions put $T_B=\bigcup_{P\in B}O_P$,
and let $\D_B$ be the diagram category on $B$. Suppose a partition
$P$ is to be added with all its strict refinements already present.
Then
\[
                     T_B\cap O_P=V_P .
\]
In fact $O_Q\cap O_P$ is the open for the common refinement whose
blocks are nonempty intersections. For $Q\in B$ this refinement
is strictly finer than $P$. The complementary closed subtopos of
$T_B$ in $T_{B\cup\{P\}}$ is therefore $T_P$ as defined above.
The restriction of an open direct image to another open is the
direct image from the intersection, by testing sections over objects
of that open. We can thus compute the new gluing locally in $O_P$.

On the diagram side, restriction to an upper set is the open
corresponding to the truth diagram with value one there and zero
elsewhere. The right adjoint of the restriction to the complementary
lower set extends by terminal entries on the upper set. Its essential
image consists exactly of diagrams terminal on that open. These
descriptions identify the exact pieces on the two sides. In particular
joint conservativity on the marked side follows successively from
open-closed recollement. A map invertible on every piece is invertible
first on the top open and then at every subsequent attachment.

We shall maintain the following properties of the inverse image
$e_B^*:\D_B\to T_B$.
\begin{enumerate}
\item On the exact piece $Q$ it is evaluation at $Q$ followed by
$a_Q^*$. The indicated partition opens have the prescribed inverse
images.
\item On diagrams pulled back from $\R_I$ there is a specified
identification with arithmetic slot evaluation, with the closed
comparisons constructed in Section~\ref{sec:incidence}.
\item On the upper interval of a parent the aligned chart diagram
is carried to the aligned neighbourhood.
\end{enumerate}
The third assertion is read on the available part of the interval.
More explicitly, on the arithmetic side start from the slot rectangle
with one $X_B$ at each label of $B$. On the closed complement of
pair separation impose equality of the two sections in that entry,
extending the condition by truth on the open. This defines a subdiagram because
if the two labels still agree at a finer partition the same equality
is repeated, and if they separate there is no condition. Intersect
these subdiagrams for all pairs in a parent. The $Q$-entry for
$Q\ge P$ is $X[Q]$ with exactly the transitions of
Section~\ref{sec:germs}. Its restriction to the strict interval is
$X[>]$. Given the first two properties the inverse image of this
subdiagram is the required subobject of the slot product. To check
the assertion, compare the two subobjects on all exact pieces.
Joint conservativity applied to their intersection identifies them.
This works for subobjects of the same identified ambient object,
without a claim that arbitrary gluing arrows are detected by the
entries.

\begin{theorem}\label{realization}
For every nonempty finite $I$ the neighbourhood image construction
on the marked site, using all arithmetic maps on the previously
constructed open, gives the topos $\D_I$. It defines a conservative
inverse image
\[
                   e^*:\D_I\longrightarrow\T_I,\qquad
                   e^* f^*\simeq a^* .
\]
The three properties above hold throughout. The resulting comparison
with diagrams is independent of the order of addition of incomparable
partitions.
\end{theorem}
\begin{proof}
Start with the separated open and the slot evaluation to $\R_I$.
Its properties follow from the construction of the open and the
absence of any closed pair on it. At a new attachment let $b^*$ be
the previously constructed inverse image on the strict interval,
and let $v,i$ denote the local open and closed inclusions. The
neighbourhoods $N_P(X)$ have the required identifications on the
strict open by the third property and on the closed by
\eqref{aligned}. Conservativity on each arithmetic entry follows
from Lemma~\ref{witness}. Proposition~\ref{propagate} proves
\eqref{special}. Theorem~\ref{image} consequently gives the
canonical inclusion
\begin{equation}\label{germmono}
              L_P F\hookrightarrow a_{P*}i^*v_* b^* F .
\end{equation}
This computation proves left exactness and accessibility of the
image rule. Neither would follow merely by taking images of a
family of natural transformations.

A diagram on the enlarged interval consists of its old part $F$,
a closed entry $Z$ and an arrow $Z\to L_PF$. Here $F$ in the
local formula is restricted to the strict interval. Compose with
\eqref{germmono} and take the adjoint
\[
                   \gamma:a_P^*Z\longrightarrow i^*v_* b^* F .
\]
If $Y$ denotes the old evaluation, use the sheaf
\begin{equation}\label{natglue}
                   v_*Y\times_{i_*i^*v_*Y}i_*a_P^*Z
\end{equation}
on the enlarged open, now with $v$ denoting the old open inclusion.
The preceding intersection calculation identifies the germ in the
two formulas. Restriction to $v$ and $i$ gives the old and new
entries and recovers $\gamma$ as the unit map. Conversely every
sheaf on this open is recovered in this way from its two restrictions
and its actual germ, by the jointly conservative open and closed
test. Thus the construction is functorial. It preserves finite limits
and small colimits, as can
be checked on both restrictions. More explicitly the comparison for
each finite limit and the comparison for each small colimit restrict
to the entrywise comparisons. It is an inverse image since it preserves
small colimits between locally presentable categories and is left
exact. The partition opens are identified on the exact pieces.

We verify the second property with its actual arrow. Let
$A=\boxtimes_{i\in I}A_i$ be a slot rectangle. On $P$ its repeated
entry is the rectangle $X$ with
$X_B=A_{i_1}\times_S\cdots\times_S A_{i_l}$ for $B=\{i_1,\ldots,i_l\}$.
This is
again an affine \'etale chart. There is a map $X[>]\to f^* A$
on the strict interval given by the appropriate projections on
each daughter. Its composite with the parent diagonals is exactly
the structural cone of the slot diagram. On the marked neighbourhood
$N_P(X)$ the same projections map to the actual evaluated slot
rectangle. On the closed piece this map identifies $a_P^*X$
with the product of the slot solutions using the closed comparisons.
On the old open it gives the indicated map by induction. By the
definition of $h_s$ in Section~\ref{sec:germs} the adjoint germ
is therefore the restriction unit of the actual slot rectangle.
Recollement identifies \eqref{natglue} with its evaluation.
The identifications are natural for chart maps, so they extend by
colimits to all sheaves. The subobject argument preceding the
theorem now gives the third property at this stage.

Conservativity follows by restricting to each piece and using
Lemma~\ref{witness}. On the arithmetic side each enlargement has
added exactly the cone of \eqref{eq:link}. On the marked side
two incomparable additions use the same old evaluations on their
strict intervals, since their overlap is already in the old open.
The two constructions agree on those opens and on their overlap,
so open descent identifies them. These identifications restrict to
the identity on the common local constructions and satisfy the
cocycle by uniqueness of gluing with given restrictions. This proves
order independence.
\end{proof}

\subsection{Which maps descend?}
A conservative inverse image need not be full. We can nevertheless
give a criterion for the maps which occur here.

\begin{proposition}\label{descentmap}
Let $F,G$ be arithmetic diagrams and $u:e^*F\to e^*G$ a map.
It descends if and only if on every exact piece its restriction is
the image of a map $u_Q:F_Q\to G_Q$. In that case the descent
is unique.
\end{proposition}
\begin{proof}
A conservative left exact functor is faithful, by applying it to
an equalizer. Thus all the proposed $u_Q$ are unique. Proceed by
the same induction as in the theorem. The old map has already
descended. In the native recollement the old and new maps commute
with the two actual germs. By adjunction this square is the square
for the two arithmetic cones followed by the inclusion
\eqref{germmono} for the target, using naturality of this inclusion.
Cancel that monomorphism. The resulting equality is exactly
compatibility with the transitions to every strict refinement.
Necessity follows on restriction.
\end{proof}

For locally constant diagrams a map of the arithmetic separated
entries determines the entire arithmetic map. This assertion follows
from Proposition~\ref{lc}. An arbitrary map of their marked evaluations
requires the compatibility just proved. One should distinguish an
arithmetic extension of a given separated map from equality with a
specified map on the whole marked site.

\subsection{Changing the lifts}
The exponent of alignment transforms according to
\[
                  n\longmapsto n+m_j-m_i
\]
when the two marks are translated by $m_i,m_j$. Indeed
$\ph^{n+m_j-m_i}\ph^{m_i}=\ph^{m_j}\ph^n$. The comparison
of chart solutions is preserved by Lemma~\ref{liftcharts}. The
separation opens and the neighbourhood subobjects are consequently
preserved, with the respective transported chart identifications.
The map \eqref{germmono} is generated by the units on exactly these
neighbourhoods, so this gives compatibility at each attachment by
induction. For successive changes of lifts the identifications
compose. This holds for the projections on charts and the transport
equation above, and then for their joint images and the pullbacks
\eqref{natglue}. In particular no invariance of all sections of the
raw direct image has been used.

\subsection{The choice still present}
The use of the image in \eqref{germmono} is an additional rule.
We give a two-label calculation to illustrate its effect. Here
$P$ has one block, the exact piece has a structural map $c$ to
$E$, and the punctured direct image is $H=a_{P*}i^*v_*b^*$.
For a constant pair on the separated arithmetic entry, its
evaluation is constant on the open. On the full marked site the
prime pattern is a disjoint-union index. Consequently on the
closed collision piece one can interchange two constant labels
over $p=2$ and keep them fixed over every other prime.

In the gluing using $H$, take both arithmetic entries to be the
constant pair. Use the usual specialization unit, precomposed on
the marked closed entry by this permutation and then adjointed.
If this arrow were induced from an arithmetic map $2\to 2$ through
\eqref{germmono}, the map would be a single function on the two
labels, by connectedness of $S$. To check the discrepancy at one
prime, restrict to a disc of Lemma~\ref{splitdisc} with a single
parent there. The two constant open germs remain distinct at the
closed restriction. Indeed if they agreed the equalizer would
contain the closed restriction, and the same covering argument as
in Proposition~\ref{propagate} would force equal constant values
on a nonempty separated field. Thus the arithmetic function would
have to be the transposition at $2$ and the identity at $3$.
This is impossible. The computation concerns the indicated arrow
between fixed entries. It does not assert local constancy in the
raw glued topos merely from local constancy of the two entries.

In the companion paper \cite{Links} the corresponding selection
question is posed for intermediate functors admitting faithful
closed-fibre probes. Under that additional hypothesis there is an
intrinsic test using two labels and lifting of epimorphisms. Here
we have constructed one particular image and verified its behaviour
on all sheaves without invoking that test.
\section{Matching along the localization}\label{sec:matching}

\subsection{The category of bundles}
Write $L=\D_I$ or $\R_I$. Let $r_L$ be restriction to the discrete
partition in the first case and the identity in the second. For a lattice
$C$ on $L$ put
\[
           C_{\A}=\A\otimes_{\Z} a^*r_L C,\qquad
           C_{\E}=\E\otimes_{\A} C_{\A}.
\]
In this formula $\Z$ on a topos denotes the constant ring object. It
has not been localized at $23$. The base $S$ controls the monodromy of
the lattices and the allowed characteristics of the tests.

\begin{definition}\label{matched}
A \emph{matched bundle} on $L$ is a triple
\[
       (C,M,\alpha),\qquad C\in\Lat(L),\quad
       M\text{ finite locally free over }\A,\quad
       \alpha:C_{\E}\xrightarrow{\sim} M_{\E}.
\]
A morphism is a pair $(c,m)$ such that
$m_{\E}\alpha=\alpha'c_{\E}$. We write $\Bun_I(L)$ for this category.
\end{definition}

The definition keeps the identification on the localization. For example
the inclusion of a regular principal ideal into the ring may become an
isomorphism there. Even if the ideal is free, a chosen generator need
not give a map from the unit triple with its prescribed identification.

\begin{proposition}\label{comparison}
Restriction and $f^*$ give inverse symmetric monoidal equivalences
\[
                       \Bun_I(\D_I)\simeq\Bun_I(\R_I).
\]
For either category the map from a Hom set to its boundary Hom set
is injective. Its image consists of those maps whose transport by the
two matchings carries $M$ into $M'$ inside $M'_{\E}$.
\end{proposition}
\begin{proof}
The first functor replaces $C$ by $C_D$, the second by $f^*C$.
The module and the identification remain unchanged. The two comparisons
are the identity and \eqref{eq:unit}, an isomorphism by
Proposition~\ref{lc}. Tensor products are taken on both entries using
the tensor product of the identifications, so the comparisons respect
the unit, symmetry and tensor constraints. For a boundary map $c$ the
only possible localized module map is
$\alpha'c_{\E}\alpha^{-1}$. The inclusions into the localizations are
monic. The indicated condition therefore gives existence as well as
uniqueness before localization.
\end{proof}

There is a useful independence implicit in this proof. If
$\tilde a:\T_I\to\D_I$ is any evaluation with $f\tilde a\simeq a$,
then $\tilde a^*C\simeq a^* C_D$ on lattices by \eqref{eq:unit}.
Thus one obtains the same category by evaluating the entire boundary
through any such lift. The assertion would fail for arbitrary sheaves.
For example a diagram with zero open abelian group and a nonzero group
on the coarsest partition restricts to zero.

\subsection{A ringed interpretation}
We record a realization of Definition~\ref{matched} to clarify the
local freeness condition. The relative Zariski topology suffices.
For a ring object $A$ in a topos $T$ write $\Spec_T A$ for the ringed
topos of its internal affine scheme with the small Zariski topology.
Internally the basis is given by the principal opens $D(s)$, with ring
$A[1/s]$. A finite family $D(s_i)$ covers the affine if the $s_i$
generate the unit ideal. These descriptions can equivalently be used
over each object of $T$, allowing covers in $T$ as well.

Set $X=\Spec_{\T_I}\A$ and $U=\Spec_{\T_I}\E$. Write $k:U\to X$ for
localization and $h:U\to L$ for projection to $\T_I$ followed by $a$
and the separated inclusion when $L=\D_I$. The latter inclusion is the
morphism with inverse image $j^*$. We can also use any lift as above.
The sheaves of the glued topos are triples
\[
                   (C,N,h^*C\longrightarrow k^*N).
\]
Finite limits and colimits are componentwise, and the same Giraud
argument as in Section~\ref{sec:boundary} applies. Take as structure
ring $(\Z,\OO_X,h^*\Z\to\OO_U)$, using $k^*\OO_X=\OO_U$.
For this last identity one can work on principal charts. Each fraction
uses finitely many denominators, and each equality holds after inverting
a further finite product. Thus both sections and their equalities come
locally from the inverse image. The boundary ring in this presentation
is the constant ring of integers. We make no local-ring assertion about it.

\begin{lemma}\label{frames}
Finite locally free modules on this ringed topos are precisely the
triples of Definition~\ref{matched}.
\end{lemma}
\begin{proof}
On the affine side the usual equivalence of vector bundles and finite
projective modules works internally. We recall the local argument.
After a cover of the base topos choose a finite principal cover on
which the bundle is free. The cover can be taken finite by the unit
ideal criterion. For the faithfully flat algebra
$A\to\prod A[1/s_i]$ the transition matrices are descent data. The
equalizer gives a module, and base change recovers the free modules
with their matrices by faithfully flat descent \cite[Expos\'e VIII]{SGA1}.
Descending the dual and evaluation and coevaluation exhibits this
module locally as a summand of a finite free module. Conversely an
idempotent matrix defines a vector bundle on the affine by the usual
minor charts.

In our application the rank on the affine is everywhere prescribed by
the boundary only after localization. We explain why the descended
module is locally free already on $\T_I$. On each prime block refine
by Lemma~\ref{fields}. A finite matrix of sections pulled back from a
single block can there be read over $\prod_\alpha W(C_\alpha^+)$.
For a matrix over the product ring $\A$, first refine so that all entries
and their idempotent equations are represented in their respective
blocks. This is possible since the projections use inverse images
of sheaves, the data are finite and equalities are local. Each
$W(C_\alpha^+)$ is local, with units detected modulo $p$ and the maximal
ideal of $C_\alpha^+$. Diagonalize the idempotent by bases of its
image and kernel in each coordinate. The change of basis matrices and
their inverses assemble in the product. After a finite clopen splitting
by ranks we obtain a free summand in each block. The matching forces
all the ranks to equal the boundary rank, since each nonempty block
remains nonzero on localization by regularity. More explicitly one may
first trivialize $a^*r_L C$, then compare these free modules over
each localized block. A nonzero commutative ring has invariant basis
number. The zero block on an empty test imposes no condition.

A locally free triple has invertible scalar-extended arrow, as one sees
in a local basis. Conversely suppose the two entries are bundles with
invertible scalar-extended arrow. For a fixed rank take the sheaves of
frames at the two entries. A boundary frame gives a frame on $U$ by
the matching. This is a section of $k^*$ of the affine frame sheaf,
since a matrix and its inverse satisfy finite equations and
$k^*\OO_X=\OO_U$. The resulting triple of frame sheaves covers the
terminal object componentwise. Evaluation on this cover supplies a
basis of the triple. This proves both directions, and the description
of morphisms follows by scalar extension.
\end{proof}

\subsection{Evaluation to finite order at a mark}
We record the behaviour of the finite arithmetic frames along the
Cartier thickenings. This is stronger than choosing frames over
the common localization, where the marked divisors have disappeared.

Let $B$ be the coordinate algebra of a finite \'etale cover of $S$.
Work in the block of a fixed mark $i$ and use the notation
\[
                 A_{i,n,l}=A_p/I_{i,n}^{\,l},\qquad l\ge1 .
\]
The scalar $23$ is a unit. Put $Z=\Spec B$ and let $Z_i$ be the
sheaf of integral solutions of this chart in the $i$-th untilt.
For a finite locally constant sheaf of sets $J$ and a ring $A'$
write $(A')^J$ for the algebra of functions on $J$, defined locally
as the product indexed by its labels.

\begin{proposition}\label{jets}
Evaluation at the translated mark induces isomorphisms of algebras
\[
 B\otimes_{\Z[1/23]}A_{i,n,l}
              \xrightarrow{\sim} (A_{i,n,l})^{Z_i}.
\]
Here the tensor expression means the internal scalar extension of
the constant algebra $B$. The isomorphisms commute with reduction
in $l$, with translation using the Witt comparison of marked
quotients, and with repetition of a chosen mark.
\end{proposition}
\begin{proof}
For $l=1$ the quotient is the integral untilt via $\theta_{i,n}$.
The map is evaluation at all the integral solutions. On a
geometric product cover the target rings are products of strictly
henselian valuation rings. In each coordinate the finite \'etale
algebra is split. Choose an enumeration of its geometric points
and lift the points. Since the rank is fixed, the resulting finitely
many sections assemble on the product. Evaluation is an isomorphism
coordinatewise and hence on the product: the scalar-extended source
is a finite projective module, a summand of a fixed finite free
module. The lists remain frames after pullback. This proves the
assertion locally and the evaluation map is defined without any
enumeration.

For $l>1$ the kernel of reduction to order one is nilpotent. Formal
\'etaleness of $B$ lifts every algebra map uniquely. This can be
checked locally after trivializing the finite solution sheaf.
The lifted evaluation is invertible by the determinant test in
local bases, since any lift of a unit modulo a nilpotent ideal
is a unit. The constructions agree on overlaps by uniqueness.
Reduction and the specified changes of marks agree at order one
by definition of the evaluation and
$\theta_{i,n+1}\ph=\theta_{i,n}$. Uniqueness gives the assertions
at every order.
\end{proof}

For a Galois cover this is a splitting equivariant for permutation
of the solution labels. In particular it applies to the covers
trivializing the coefficient representations of
Proposition~\ref{prod}. The evaluation of each frame extends to
every fixed order. The statement concerns an inverse system with
specified transition maps. It does not require inverse image in
another prime block to preserve its infinite limit.

\begin{remark}
The ideal $I_{i,n}$ rather than the cyclotomic ideal $K_{i,n}$
is used here. The former cuts out the indicated untilt, whereas
the latter solves the difference equation of Lemma~\ref{tail}.
Replacing $I_{i,n}^{\,l}$ by the product of unrelated translated
ideals would give a different extension problem.
\end{remark}
\subsection{Embedded ideals}
If $J$ is an invertible fractional $\A$-ideal inside $\E$ with
$J_{\E}=\E$, let $\wt J$ denote the matched line with boundary $\Z$,
module $J$ and matching inverse to the localized inclusion. Products
of these lines correspond to multiplication of fractional ideals. The
dual corresponds to $J^{-1}$. We will systematically identify the
localization of any matched bundle with its boundary realization by
means of $\alpha^{-1}$. In these coordinates the matching of $\wt J$
is the identity.

For a representation $V$ of $\Pi^I$ as in Proposition~\ref{prod}
let $H(V)$ be the triple with boundary the associated lattice extended
by $f^*$, integral module its $\A$-realization and identity matching.
By construction $H$ respects duals and tensor products.
Proposition~\ref{comparison} proves the assertion about bundles in
Theorem~\ref{main}(2).

\section{Finite systems on the ringed construction}\label{sec:finite}

We compare finite systems, first on the relative affines and then
on their gluing. The integral assertion we will use is full faithfulness
of restriction. It suffices because the boundary supplies an integral
object with which to compare a given one.

\subsection{The finite nature of chart data}
On a fixed prime pattern write $q_p$ for the projection of the product
of the block topoi to the $p$-th one. We record explicitly a property
of such projections. It avoids any exchange of an infinite product
with an inverse image.

\begin{lemma}\label{finitechart}
Let $B$ be a sheaf of rings on the $p$-block site. Given a finite list
of sections of $q_p^*B$ on a rectangle, and a finite list of polynomial
identities among them, locally for the separate topology the sections
come from the $p$-block and the identities hold there. The assertion
applies simultaneously to finitely many lists, each in its own block.
\end{lemma}
\begin{proof}
The inverse image is obtained by sheafifying the presheaf assigning
to a rectangle the sections on its $p$-factor. For example, on
representables this is the projection formula for a tuple with all
other factors terminal, and the general statement follows by the
colimit presentation. Thus each section is locally represented by
one section on that factor. Use a common covering refinement for
the finite list. Equality of two represented sections in the
sheafification is locally equality in the presheaf, so a second
refinement realizes all the polynomial identities there. Each
subsequent refinement pulls the block data back along the corresponding
block map. This allows successive treatment of all the finitely many
lists. Empty rectangles impose no condition.
\end{proof}

After this refinement one may pass to Lemma~\ref{fields} in each
block. For a finite list of data the resulting calculation uses
ordinary products of Witt rings. For instance a projective module
given by one idempotent matrix uses finitely many entries and
equations. By contrast there is no assertion that a whole sequence
of sections from the other factors can be made constant on the same
refinement. This is the reason we formed $W(R_p^+)$ before applying
$q_p^*$.

\subsection{Idempotents}
For a commutative ring object $B$ write
$\operatorname{Idem}(B)=\{b\in B:b^2=b\}$. This is an object
of the base topos, with the usual Boolean operations.

\begin{proposition}\label{idem}
The localization \eqref{loc} induces an isomorphism
\[
             \operatorname{Idem}(\A)
                     \xrightarrow{\sim}\operatorname{Idem}(\E).
\]
The same conclusion holds after restriction to a slice of the
marked topos.
\end{proposition}
\begin{proof}
Only surjectivity requires a proof. Locally represent an idempotent
by a fraction and its equation by clearing a finite list of
denominators. Indeed a localization of ring sheaves is obtained by
sheafifying the ordinary local fractions. A section and an equality
each require only finitely many generators locally. Use local
generators of the translated ideals from Lemma~\ref{tail}.
Apply Lemma~\ref{finitechart} and pass to product covers in all
blocks. Each denominator is nonzero in every coordinate of its
active block and is a unit on the other blocks. For the translated
tails this follows from the construction by primitive systems of
roots, which remain primitive at field coordinates. Integers remain
nonzero in the Witt domains.

A localization of the ordinary product $\prod_\alpha W(C_\alpha^+)$
at such elements injects into the product of the coordinate fraction
fields. In this last product an idempotent has only values zero and
one. The corresponding tuple already belongs to the original
integral product. The injection identifies it with the given fraction
where that fraction is defined. Combining the finitely many blocks
gives a local integral lift. Two lifts agree by injectivity of
$\A\to\E$, so they descend. The calculation is local on the original
test, giving also the slice assertion.
\end{proof}

For example, one can invert an arbitrary number of translated
denominators in \eqref{loc} and still use the same argument. It is
the particular section being lifted which has finite data. No
assertion about a uniform list for every section of $\E$ is required.

\subsection{Relative \'etale affines}
We give a second realization useful for finite covers. For an internal
ring $B$ on a topos $T$ denote by $\operatorname{Et}_T(B)$ the
relative small \'etale topos, using affine \'etale charts of finite
presentation. Over an object of $T$ one allows a chart, morphisms
of charts and their covering families there. One sheafifies for
descent on the base as well as for the internal \'etale covers.
Equivalently one can work with presentations after passing to
covers in $T$. We recall why the finite algebra statements in this
description have their ordinary meaning.

\begin{lemma}\label{etaleaff}
On a relative \'etale affine, vector bundles correspond to finite
projective modules in the base topos, with finite projectivity
understood locally on that base. Finite locally constant sets
correspond contravariantly to finite \'etale algebras. Both
correspondences commute with scalar extension.
\end{lemma}
\begin{proof}
We describe the descent argument to specify its use with a variable
ring. Locally in the base, choose a finite family of affine \'etale
charts on which there are bases of a bundle. A cover of the affine
can be refined in this manner since the images are open and the
affine is quasi-compact internally. In terms of presentations, one
may refine through standard \'etale charts and principal opens. The
assertion that finitely many principal opens cover is witnessed by
one expression for $1$ in the generated ideal. The finite family
of charts gives a faithfully flat algebra by taking their product.
The usual equalizer for faithfully flat descent identifies the
module on the affine, and recovers maps \cite[Expos\'e VIII]{SGA1}.
To see finite projectivity directly, descend the dual, the evaluation
and the coevaluation as well. Locally the image of $1$ under the
coevaluation is a finite sum of simple tensors. The triangle identity
then factors the identity of the descended module through a finite
free module. Conversely an idempotent matrix has the usual rank and
minor charts on which its image is free.

For a finite set use its algebra of functions. Over the trivializing
charts this is a finite product of the structure ring. A homomorphism
between such products is given by the images of their elementary
idempotents. In each target coordinate these form an orthogonal
partition of $1$, which is precisely a locally constant map of the
finite sets in the reverse direction. Thus the construction is fully
faithful in the split case and by descent in general. Descend the
multiplication, unit and inverse of the trace pairing with the finite
projective module. The perfect trace criterion for finite projective
algebras is the finite \'etale criterion \cite[Tag 0BJF]{Stacks}.
Conversely on each rank piece of a finite \'etale algebra, the open
and closed subspace of its fibre power parametrizing an ordering of
the distinct geometric points is a surjective finite \'etale cover
splitting the algebra. Rank zero gives the empty set and requires no
ordering choices.

The modules, operations, trace inverse and the identities just used
can all be expressed locally in finite matrices. Changes of base of
a split object and its comparison isomorphisms are the ordinary ones,
so descent gives the stated scalar compatibility.
\end{proof}

Put
\[
     X_{\et}=\operatorname{Et}_{\T_I}(\A),\qquad
     U_{\et}=\operatorname{Et}_{\T_I}(\E),\qquad
     k_{\et}:U_{\et}\longrightarrow X_{\et}.
\]
These relative topoi are used only for the comparison in this
section. We distinguish them from the relative Zariski topoi in
Lemma~\ref{frames}.

\begin{proposition}\label{restriction}
The restriction
\[
        k_{\et}^*:\Fin_{\rm lc}(X_{\et})
                           \longrightarrow\Fin_{\rm lc}(U_{\et})
\]
is fully faithful.
\end{proposition}
\begin{proof}
By Lemma~\ref{etaleaff}, locally on the base present the two
algebras by finite idempotent matrices with multiplication, unit
and inverse trace pairing. Their identities are finite equations.
After decomposing by the active prime idempotents, use
Lemma~\ref{finitechart} and a product cover. Each coordinate Witt
ring is strictly henselian as in Lemma~\ref{liftcharts}. Thus both
finite \'etale algebras split there as finite products of that ring.
Their ranks are bounded by the sizes of the two matrices. Partition
the coordinates into finitely many subsets by the two ranks. This
gives a clopen decomposition on the block and the splitting matrices
and their inverses assemble on each part. In this argument a
projective summand of a fixed finite free module is used, so each
matrix to be assembled has uniformly bounded size. Different prime
blocks are separated on the relative affine by their central
idempotents.

A map between split covers over $\E$ is a finite table of idempotents
as in Lemma~\ref{etaleaff}. Each entry lifts uniquely by
Proposition~\ref{idem}. Orthogonality and the row-sum equations hold
before localization by injectivity. This gives existence and uniqueness
on the splitting pieces. To see the same uniqueness on their overlaps,
apply the argument again locally on the overlap or simply compare
the two idempotent tables in a common splitting. Descent gives a
unique integral map.
\end{proof}

\subsection{The boundary determines the finite cover}
Let $b:\T_I\to L$ be $a$ if $L=\R_I$ and $e$ if $L=\D_I$.
With $\pi:X_{\et}\to\T_I$ the projection, set
$h=b\pi k_{\et}$. Form the topos $\mathcal Y_L$ of triples
\[
                 (C,N,h^*C\to k_{\et}^*N).
\]
We use the actual evaluation of Theorem~\ref{realization} on the
collision side. All arrows in this paragraph are arrows of sheaves
of sets.

\begin{lemma}
A triple is finite locally constant precisely when both entries
are finite locally constant and the arrow is an isomorphism.
\end{lemma}
\begin{proof}
Necessity follows on a trivializing cover by comparing the labels
as in Proposition~\ref{lc}. For sufficiency first decompose the
entries by the cardinalities of the fibres, locally constant
integer-valued functions. The arrow respects this decomposition,
so the cardinality pieces give subterminal triples covering the
terminal object. On a given piece take the two sheaves of bijections
from the constant set of the given size. The arrow identifies the
pulled back frame sheaves since the bijection condition is a finite
system of equations. These frames form a covering object componentwise,
and evaluation gives the required trivialization.
\end{proof}

\begin{theorem}\label{finitecomparison}
The boundary projection and the indicated arithmetic fibre functor
give equivalences
\[
        \Fin_{\rm lc}(\mathcal Y_L)
          \simeq\Fin_{\rm lc}(L)\simeq\Fin(\Pi^I)
\]
compatible with restriction from the collision boundary to the
separated one.
\end{theorem}
\begin{proof}
The inverse to the first functor sends $C$ to the triple with second
entry $\pi^* b^*C$ and identity comparison. For a general finite
triple the given arrow is an isomorphism between the restrictions of
$\pi^* b^*C$ and $N$. It extends uniquely across the localization
by Proposition~\ref{restriction}, as does its inverse. Uniqueness
shows the extensions are mutually inverse and natural on maps.
Apply Propositions~\ref{lc} and \ref{prod}. The comparison with
the separated case is induced by the isomorphism
$e^*f^*\simeq a^*$ applied to the boundary local systems.
\end{proof}

This proves an extension statement for finite systems on the glued
space. In the proof the object $\pi^* b^*C$ was available before
extending the identification. The argument does not assert that
every finite \'etale cover of $U_{\et}$ extends to $X_{\et}$.

\subsection{Scalar extension at the boundary}
There is also a useful way to replace the constant integer ring on
$L$ by its relative \'etale affine. Write
$B_L=\operatorname{Et}_L(\underline{\Z})$. A bundle on $B_L$
is the same as a lattice on $L$. Indeed Lemma~\ref{etaleaff}
gives locally a finite idempotent matrix over the constant integers.
After an additional covering its finitely many entries are ordinary
integers. The image of an integral idempotent matrix is free, and
the equalizer description recovers all maps. Conversely every local
basis of a lattice extends to one of the associated bundle.

Use the map $h':U_{\et}\to B_L$ induced by $b$ and the scalar map
$\Z\to\E$. In the gluing with $X_{\et}$ take the structure arrow
\[
              (h')^*\OO_{B_L}\longrightarrow
              \OO_{U_{\et}}=k_{\et}^*\OO_{X_{\et}} .
\]
For the last equality a finitely presented \'etale algebra over
the localization descends locally to a finite stage. One can
check this on standard \'etale presentations. The polynomial, its
inverted derivative, additional localizations and each given
section or equality use finitely many coefficients and denominators.
After clearing these, the chart is over a principal open of the
integral affine, which itself is \'etale over the latter. This
computes the inverse image of the structure sheaf.

A module arrow is therefore linear only after the indicated scalar
extension on the left. The frame proof of Lemma~\ref{frames}, now
using Lemma~\ref{etaleaff} on each side, identifies vector bundles
on this gluing with Definition~\ref{matched}. On the collision side
the substitution of $a^* C_D$ for $e^*C$ is justified by
\eqref{eq:unit}. We have consequently identified the same tensor
category using two ordinary choices of affine topology. No equivalence
between the topoi of all sheaves in these two choices is needed.
\section{Weights and partial Frobenius}\label{sec:weights}

\subsection{The tensor functor}
Let $\mathcal C_I$ be the category of finitely supported $\Z^I$-graded
objects in $\Rep_\Z(\Pi^I)$. Morphisms preserve the grading. The tensor
product and the dual are given by
\[
 (W\otimes V)_u=\bigoplus_{w+v=u}W_w\otimes V_v,\qquad
 (W^\vee)_w=(W_{-w})^\vee .
\]
Write $\mathcal C_I^0$ for the full subcategory supported on the kernel
of $\Z^I\xrightarrow{\sum}\Z$. For $w\in\Z^I$ put
\begin{equation}\label{eq:H}
             T^w=\bigotimes_i\wt{\K}_i^{\,w_i},\qquad
             \cH(W)=\bigoplus_w T^w\otimes H(W_w).
\end{equation}
We use $\wt{\K}_i$ for $\widetilde{\K_i}$ and the same convention
for $\Id$. A negative exponent denotes a power of the dual.

\begin{proposition}\label{tensor}
Formula \eqref{eq:H} defines a strong symmetric monoidal functor to
$\Bun_I(\D_I)$. It preserves duality.
\end{proposition}
\begin{proof}
On two homogeneous factors use multiplication inside $\E$ to identify
$T^w\otimes T^v$ with $T^{w+v}$. This is an isomorphism since locally it
multiplies two generators of free fractional ideals. It is the identity
on the boundary. All associativity and symmetry diagrams reduce to those
for multiplication of fractions and tensor products of lattices.
Distributing over the finite direct sums proves the assertion. The
evaluation pairing on the lines is multiplication to $T^0$.
\end{proof}

\subsection{The integral Hom calculation}
The following observation accounts for the direction of the inequality
in Theorem~\ref{main}. If $b\le0$, then $\A\subset\prod_i\K_i^{b_i}$.
A positive component can be tested independently of the signs of all
others by choosing $\lambda$ injective.

\begin{lemma}\label{vanish}
Let $W,V$ be two integral representations as above. If $b_i>0$ for some
$i$, any boundary map $c:W\to V$ whose realization carries $W_{\A}$ into
$(\prod_k\K_k^{b_k})V_{\A}$ is zero.
\end{lemma}
\begin{proof}
Choose distinct primes outside $23$ for the labels. For each prime
take the tilt of the completed algebraic closure of $\Q_p$ with its
usual untilt and rank-one integral ring. On this test the arithmetic
fibre functors on finite \'etale covers are ordinary geometric fibres,
since the integral rings are strictly henselian. More explicitly, choose
one finite Galois cover in each coordinate trivializing both representations
and choose a lift of the closed point to it. The resulting sections give
frames over this test. In these coordinates the map is an integral matrix
representing $c$ in a fibre of the local systems.

Project to the block at $p=\lambda(i)$. All other ideals are units on
this block. By Lemma~\ref{tail},
\[
                K_{i,0}\subset I_{i,-1}=\ker\theta_{i,-1}.
\]
Thus every entry of the matrix maps to zero under $\theta_{i,-1}$.
Its restriction to $\Z$ is injective because the untilt has characteristic
zero. All entries vanish. The fibre functor on the representation category
is faithful, proving the lemma.
\end{proof}

\begin{theorem}\label{hom}
For all $W,V\in\mathcal C_I$ there is a natural identification
\[
 \Hom_{\Bun_I(\D_I)}(\cH(W),\cH(V))
       =\bigoplus_{v\leq w}\Hom_{\Pi^I}(W_w,V_v).
\]
Composition on the right is matrix multiplication. Consequently the
restriction to $\mathcal C_I^0$ is fully faithful.
\end{theorem}
\begin{proof}
Use the projections and inclusions of the summands. On a component
$w\to v$ the boundary map is an equivariant homomorphism by
Propositions~\ref{prod} and \ref{lc}. Cancelling the source line,
Proposition~\ref{comparison} asks whether its integral matrix has values
in the fractional ideal of weight $v-w$. If $v\le w$ this holds for
every integral matrix. Otherwise Lemma~\ref{vanish} forces the matrix
to vanish. Uniqueness of the lift proves the composition statement.
For equal total weights $v\le w$ implies $v=w$.
\end{proof}

\begin{remark}
For one leg the balanced subcategory has just weight zero. For two legs
its weights are $(n,-n)$ for all $n\in\Z$. On the larger category a
nonzero decreasing map already occurs from $\wt{\K}_i$ to the unit.
This is the inclusion of an ideal. It explains why one cannot discard the
weight condition in the full faithfulness statement.
\end{remark}

\subsection{Recovering the individual weights}
Even without a total degree constraint, the additional morphisms do
not identify different graded objects. Here is a precise version.

\begin{corollary}\label{triang}
Two objects $\cH(W)$ and $\cH(V)$ are isomorphic if and only if
$W_w\simeq V_w$ as integral $\Pi^I$-representations for every $w$.
For a nonzero $W$, put $A_W=\End(\cH(W))$. There is a split surjection
\[
             A_W\longrightarrow\prod_{w\in\operatorname{supp} W}
                                     \End_{\Pi^I}(W_w)
\]
whose kernel $N_W$ satisfies $N_W^\ell=0$, where $\ell$ is the largest
number of elements of a chain in the support for the coordinatewise
order. In particular every direct summand of $\cH(W)$ is isomorphic
to an object of the same form.
\end{corollary}
\begin{proof}
Taking the diagonal blocks respects composition, since $w\le v\le w$
forces $v=w$. This proves necessity in the isomorphism assertion and
diagonal maps give the converse and the splitting. A nonzero entry
in a product of $r$ strictly decreasing matrices needs a chain of
$r+1$ distinct weights. This proves the nilpotence bound.

Let $e$ be the idempotent defining a summand and $d$ its diagonal part.
Then $d^2=d$ and $z=ed+(1-e)(1-d)$ satisfies $ez=zd$. Its reduction
modulo $N_W$ is $1$, so $z$ is invertible by a finite geometric series.
Thus $e$ and $d$ are conjugate. Each image $d_w W_w$ is a finite free
abelian group stable under $\Pi^I$, and their graded family realizes the
image of $d$.
\end{proof}

For example, for one leg and one copy of the trivial representation in
each weight $0,\ldots,r-1$, the endomorphism ring is the ring of upper
triangular integral matrices in the indicated order. The product of
the $r-1$ adjacent elementary maps from higher to lower weights is
nonzero. Thus the bound in Corollary~\ref{triang} can be attained.

\subsection{Partial shifts}
Write $\sigma_i$ for the automorphism of marked tests translating $d_i$
to $\ph d_i$. We use $\sigma_i^*$ for precomposition on the corresponding
families, so $\sigma_i^*\K_{i,n}=\K_{i,n+1}$. On other labels the
ideals are unchanged. The maps preserve covers, fix $\A$ and preserve
the localization \eqref{loc}. On the boundary we use the identity and
the evaluation identifications of Section~\ref{sec:site}. For
$m\in\Z^I$ write $\sigma^m=\prod_i\sigma_i^{m_i}$.

For an invertible ideal $J$ we abbreviate scalar extension to
$\A[1/J]$ by $M[1/J]$. The following definition uses the orientation
from the shifted bundle to the original.

\begin{definition}\label{def:sht}
A generalized absolute shtuka in the marked model is a matched bundle
$(C,M,\alpha)$ together with isomorphisms
\[
        \Phi_i:(\sigma_i^*M)[1/\Id_i]\xrightarrow{\sim}M[1/\Id_i]
        \qquad(i\in I)
\]
which induce the identity in the common boundary coordinates over $\E$
and satisfy
\begin{equation}\label{eq:coc}
       \Phi_i\circ\sigma_i^*\Phi_j
        =\Phi_j\circ\sigma_j^*\Phi_i
        \qquad\text{over }\A[1/(\Id_i\Id_j)]\quad(i\ne j).
\end{equation}
Morphisms commute with the $\Phi_i$ on their domains.
\end{definition}

The condition over $\E$ is strong. The isomorphisms, when they exist,
are unique, since each partially localized module injects into its
localization over $\E$. The same observation proves \eqref{eq:coc}
once existence is known and shows that any morphism of the underlying
matched bundles commutes with the given shifts. Existence asks for
equality of two lattices after inverting just one divisor.

\begin{proposition}\label{shifts}
The functor $\cH$ takes values in generalized absolute shtukas.
For a translation by $m$ the ratio of the translated fractional line
to the original line in weight $w$ is $\prod_i Q_i(m_i)^{w_i}$, where
\[
 Q_i(n)=\K_{i,n}\K_i^{-1}=
 \begin{cases}
  \displaystyle\prod_{0\le h<n}\Id_{i,h}&n\ge0,\\[4pt]
  \displaystyle\prod_{n\le h<0}\Id_{i,h}^{-1}&n<0 .
 \end{cases}
\]
The composite comparison is defined off the traversed divisors.
\end{proposition}
\begin{proof}
Telescope the equalities in Lemma~\ref{tail}, using the inverse equality
for a negative step. For one forward step the ratio is $\Id_i^{w_i}$,
a unit after inverting $\Id_i$. Take the identity in the common
localized boundary coordinates. The arithmetic factor is unchanged
under the canonical transport of its integral evaluations. Thus the
identity gives precisely the required isomorphism on this domain.
For integers $n,r$ the identity
\[
                 Q_i(n+r)=Q_i(n)\,(\sigma_i^n)^* Q_i(r)
\]
is cancellation of the middle fractional ideal. Different labels commute
by multiplication of ideals. This proves transitivity on common domains,
including paths with negative steps. The tensor constraints of
Proposition~\ref{tensor} are compatible with the identities in these
coordinates.
\end{proof}

Together with Theorem~\ref{hom} this proves Theorem~\ref{main}(3).
For the simultaneous forward shift, Remark~\ref{shiftremark} also applies
to the coefficient factor, whose transition matrices have integer entries.
In local frames the resulting comparison is consequently a Witt Frobenius
comparison off $\prod_i\Id_i$.

\section{Recovering filtrations without a grading}\label{sec:filters}

The matrices of Theorem~\ref{hom} have an interpretation which
does not require a chosen grading. It also gives a way to recognize
the part of the category described by \eqref{eq:H}. We keep the
integral structure at every step. A splitting over the rationals
need not give the requisite integral splitting.

The construction is a version of the Rees construction with invertible
fractional ideals in place of formal variables. The use of several
compatible filtrations has a familiar analogue in Klyachko's description
of toric vector bundles, reviewed in \cite{Payne}. Here we work with
integral arithmetic actions. Our recovery argument uses a different
prime block for each filtration and the translated kernel just before
the mark.
\subsection{Simultaneously split filtrations}
Let $G=\Pi^I$. Consider an integral representation $W$ of $G$
and an increasing filtration $F_{i,a}W$ by $G$-submodules for each
$i\in I$, indexed by $a\in\Z$. We require it to be zero for
sufficiently negative $a$ and all of $W$ for sufficiently positive
$a$. Write
\[
                     F_w W=\bigcap_i F_{i,w_i}W.
\]
We say that the filtrations are simultaneously split if there is
a finite decomposition by $G$-submodules
\begin{equation}\label{splitting}
           W=\bigoplus_v W_v,\qquad
           F_{i,a}W=\bigoplus_{v_i\le a} W_v .
\end{equation}
The decomposition is required to exist and is not included in the
data. Write $\mathcal F_I$ for the category of these objects with
equivariant maps preserving every filtration. The tensor filtration
on $W\otimes V$ in the $i$-th coordinate is
\begin{equation}\label{tensorf}
              F_{i,a}(W\otimes V)
                =\sum_{b+c=a}F_{i,b}W\otimes F_{i,c}V .
\end{equation}
The unit has jump at zero in every coordinate. Define
$F_{i,a}(W^\vee)$ as the annihilator of $F_{i,-a-1}W$.
A simultaneous splitting shows that these operations remain in
$\mathcal F_I$, with weights added under tensor product and negated
under duality.

Write $\mathcal W_I$ for the full replete subcategory of matched
bundles consisting of the objects isomorphic to some $\cH(W_\bullet)$.
It has the full bundle maps, including the decreasing maps of
Theorem~\ref{hom}. We will prove an equivalence
\[
                         \mathcal F_I\simeq\mathcal W_I.
\]
It will be over the category of integral boundary representations.

\subsection{Constructing the integral module}
For a boundary representation $W$ write $W_\A$ for the realization
used in $H(W)$. For $w\in\Z^I$ put $K^w=\prod_i\K_i^{w_i}$
as a fractional ideal in $\E$. Given filtrations define a submodule
of $W_\E$ by
\begin{equation}\label{rees}
               M(F)=\sum_{w\in\Z^I} K^w (F_w W)_\A .
\end{equation}
This expression makes sense canonically. The submodules appearing
in it are direct summands before multiplying by the fractional
ideal, by \eqref{splitting}. Although written as a sum over all
integers, it is enough to sum over a finite box containing the jumps.
Below the box in one coordinate the term vanishes. Above the box
in a coordinate the filtration no longer grows and the fractional
ideal can only shrink.

\begin{lemma}\label{reessplit}
For every simultaneous splitting the submodule \eqref{rees} equals
\[
                      \bigoplus_v K^v(W_v)_\A .
\]
In particular it is finite locally free and spans $W_\E$ after
localization. The matched bundle with this module and the identity
in boundary coordinates is functorial in filtered maps.
\end{lemma}
\begin{proof}
A fixed summand $W_v$ occurs in $F_w W$ precisely for $v\le w$,
apart from zero summands. For these $w$, $K^w\subset K^v$ since
each $\K_i$ is integral. Equality occurs at $w=v$. This gives
the stated equality of submodules. The summands are locally free
and become the full summands over $\E$. A filtered map carries
each term of the defining sum into the corresponding term for its
target.
\end{proof}

\begin{theorem}\label{filtered}
The assignment $F\mapsto M(F)$, with its boundary and matching,
is a strong symmetric monoidal equivalence
$\mathcal F_I\to\mathcal W_I$. The same is true with the partial
comparisons of Definition~\ref{def:sht} on the target.
\end{theorem}
\begin{proof}
For essential surjectivity give a graded representation the
filtrations in \eqref{splitting}. The previous lemma yields its
matched bundle. Given two filtered objects choose splittings to
test a map. Its matrix has the component $W_w\to V_v$ zero whenever
$v_i>w_i$ for some $i$ if and only if it preserves every filtration.
These are exactly the allowed maps by Theorem~\ref{hom}, proving
full faithfulness without a choice in the resulting Hom identification.

The map of tensor products is induced by multiplication of fractional
ideals in the common localization. In the chosen splittings
\eqref{tensorf} gives the convolution of the gradings, so this map
is an isomorphism by Proposition~\ref{tensor}. The map itself is
determined by the boundary and hence independent of those splittings.
The same reasoning applies to the unit, symmetry and duality.
The partial comparisons exist by Proposition~\ref{shifts} after
choosing splittings. They are unique in the common coordinates, so
they are independent of this choice and commute with all maps.
\end{proof}

\subsection{Reading the filtrations at one tuple}
We give a direct inverse on the essential image. It uses a single
choice of pairwise distinct primes and all the coordinates of the
resulting test. Choose the field test of Lemma~\ref{vanish}.
For $i$ let
\[
 A_i=W(\OO_{C_i^\flat}),\qquad \mathfrak p_i=I_{i,-1},
 \qquad B_i=(A_i)_{\mathfrak p_i},
\]
where $C_i$ is the completed algebraic closure of $\Q_{\lambda(i)}$
used for the untilt. In this paragraph the symbol $A_i$ denotes the
single Witt ring of this test. Write $z_i$ for a generator of
$\mathfrak p_i B_i$. The ideal is prime, with characteristic-zero
quotient before localization. In particular every nonzero integer
is a unit in $B_i$.

Trivialize the arithmetic coefficient by a frame on a finite Galois
cover and choose the evaluation of this frame at the field tuple.
Equivalently choose identifications of the geometric fibre functors
with the generic one on the finite covers involved. On the essential
image the module in these coordinates is an ordinary lattice in
$W\otimes_\Z\operatorname{Frac}(A_i)$ after projection to block $i$
and localization at $\mathfrak p_i$. Denote it by $M_i$. Concretely
one obtains it by evaluating the finite matrices of a local splitting
at the field, taking their images and extending scalars to $B_i$.
For \eqref{rees} the entries are sums of principal fractional ideals
in the chosen frames. An isomorphism of matched bundles transports
these embedded modules by its boundary matrix.

\begin{lemma}\label{valuation}
The image of $\K_i$ in $B_i$ is $z_i B_i$ and that of every other
$\K_j$ is $B_i$. For a simultaneous splitting one has
\[
                  M_i=\bigoplus_w z_i^{w_i}(W_w\otimes B_i).
\]
\end{lemma}
\begin{proof}
The other labels have different primes. Lemma~\ref{tail} gives
$K_{i,0}=I_{i,-1}K_{i,-1}$. A generator of $K_{i,-1}$ is
$\ph^{-1}\nu$. Its reduction under $\theta_{i,-1}=\theta_i\ph$
is $\zeta_p-1$, which is nonzero also for $p=2$. This generator
therefore becomes a unit at $\mathfrak p_i$. The formula follows
from Lemma~\ref{reessplit}.
\end{proof}

\begin{proposition}\label{readf}
For $M\in\mathcal W_I$, with boundary fibre $W$, one recovers
the filtrations by the rule
\begin{equation}\label{read}
           F_{i,a}W=\{x\in W:z_i^a x\in M_i\}.
\end{equation}
It is independent of the chosen generators, primes and compatible
geometric frames. In particular the individual submodules, not
just their ranks, are determined by the matched bundle.
\end{proposition}
\begin{proof}
Compute in a presentation as in the lemma. If $w_i\le a$, every
element of $W_w$ passes the test. If $w_i>a$, a nonzero component
would have a nonzero integral coordinate divisible by $z_i$ in
$B_i$, impossible since that coordinate is a unit. Thus the rule
recovers precisely \eqref{splitting}. This calculation applies at
every such tuple and for any generator. A change of fibre comparison
acts by the arithmetic group on a simultaneous finite quotient,
and each displayed submodule is invariant under that action.
Finally the calculation is transported by a matched isomorphism.
Hence no choice of presentation is retained.
\end{proof}

The use of $I_{i,-1}$ instead of $I_{i,0}$ in this formula is forced
by the convention for $\nu$. At the latter kernel the same generator
$\nu$ already reduces to $\zeta_p-1$. Localizing there would make
$\K_i$ a unit and would remove the jump.

\subsection{The associated graded and balanced objects}
For any $w$ define
\[
             \operatorname{gr}_w^F W=
       F_w W\bigg/\sum_{i\in I}F_{w-e_i}W .
\]
In a simultaneous splitting the denominator consists of all summands
$v\le w$ with at least one strict inequality. Thus the graded
quotient is isomorphic to $W_w$. The quotient itself is canonical
and is finite free over $\Z$. If all the nonzero weights have the
same total degree, no two distinct ones are comparable. In that case
each $F_w W$ at a nonzero graded weight maps isomorphically to its
graded quotient. The inclusions of these intersections give a
canonical direct sum decomposition. In particular for total degree
zero the grading used in Theorem~\ref{main} can be recovered without
ever choosing a splitting. This gives another explanation of the
full faithfulness on the balanced category.

\begin{example}
For two weights $0$ and $1$ in a single coordinate, let the fibre
be $\Z e_0\oplus\Z e_1$ with trivial arithmetic action. The term
of filtration degree zero is $\Z e_0$. Choosing $e_1+n e_0$ instead
of $e_1$ for any integer $n$ gives the same filtered object. In the
module $\A e_0+\K_1 e_1$ this changes a lifted generator by an
element already in $\A e_0$. Thus the ambiguity in a splitting is
visible directly in the integral lattice. It is the strictly
triangular ambiguity of Corollary~\ref{triang}.
\end{example}

\subsection{An integral restriction on the essential image}
A filtration of a representation can split over $\Q$ and split as
a filtration of plain abelian groups while failing \eqref{splitting}.
For example let $\Pi$ act through the quadratic quotient of
$\Q(\sqrt{-23})/\Q$ by interchanging $e_1,e_2$ in $W=\Z^2$.
The quadratic discriminant is $-23$, so this is allowed over $S$.
Take one filtration with
\[
                  F_{-1}=0,\qquad
                  F_0=\Z(e_1+e_2),\qquad F_1=W .
\]
The only possible equivariant complementary rational line is the
sign line. Its integral points together with $F_0$ have index two
in $W$. Therefore no equivariant integral complement exists. This
filtration cannot be the output of \eqref{read} on $\mathcal W_I$.
It is natural to ask for a larger category allowing such examples.

In fact the same ideal formula produces some objects beyond the
split image. We give the construction for one label, where no
simultaneous splitting of several filtrations is required.

\begin{proposition}\label{nonsplit}
Let $W$ be a finite free arithmetic representation with a finite
increasing filtration by invariant saturated subgroups, indexed by
$\Z$ and constant at zero and $W$ near the two ends respectively.
Then
\[
                         \sum_a \K_1^a(F_a W)_\A
\]
defines a generalized absolute shtuka in one label. This construction
is fully faithful for filtration-preserving equivariant maps. It
preserves the tensor product with filtration \eqref{tensorf}.
For the preceding permutation representation its value does not
belong to $\mathcal W_{\{1\}}$.
\end{proposition}
\begin{proof}
Each successive quotient is finite free over $\Z$ by saturation.
Over a finite arithmetic frame cover the filtration becomes constant.
There choose an integral adapted basis by splitting the successive
quotients as abelian groups. The argument of Lemma~\ref{reessplit}
gives a sum of powers of $\K_1$ in these coordinates. Thus the
displayed module is locally free and spans after localization.
Since the sum is defined directly by the invariant subgroups, these
local descriptions give one global submodule. Translating $\K_1$
multiplies it by $\Id_1$ and leaves the coefficient filtration
unchanged. Hence the rational identity is an isomorphism off
$\Id_1$, as required.

Any filtered equivariant map respects the defining sums. Conversely
a matched morphism induces an equivariant boundary map. In adapted
bases at a geometric field the calculation of Lemma~\ref{valuation}
and \eqref{read} uses only an integral splitting of the fibre. Hence
that boundary map preserves each filtration subgroup. Uniqueness
follows from Proposition~\ref{comparison}. Adapted bases also show
that \eqref{tensorf} is saturated and the multiplication map on
the realizing modules is an isomorphism. These maps agree on overlaps
because their boundary maps agree. Finally \eqref{read} recovers
the nonsplit filtration in the example, whereas every object in
$\mathcal W_{\{1\}}$ has an equivariantly split filtration by
Theorem~\ref{filtered}.
\end{proof}

The same proof in several labels works for filtrations admitting
a common integral splitting after forgetting the action. One must
still require that such a common splitting exists. For example in
a two-dimensional vector space three distinct lines cannot all be
coordinate lines of the same basis. Three filtrations having those
lines as their only proper nonzero steps violate the premise already
over a field.
\section{Repetition and ordered modifications}\label{sec:hecke}

\subsection{Repetition of labels}
Let $u:I\twoheadrightarrow J$. A $J$-marked test gives an $I$-marked
test by repeating the mark of $j$ at all $i$ above it. This defines a
restriction functor on the marked sheaves used here. Indeed the slice
below a repeated test is unchanged on deleting the duplicate marks.
Every pullback of a repeated mark repeats its induced untilt, and the
covers on the slice are the same. In particular restriction commutes with
sheafification and with the local operations defining the ideals.
Surjectivity guarantees that the set of active primes is unchanged.
The rings $\A$ and $\E$ therefore restrict to the corresponding rings
for $J$.

On the boundary a partition $P$ of $J$ gives the partition $u^{-1}P$
of $I$ with blocks $u^{-1}B$, $B\in P$. Restrict a diagram to these
entries and identify the block sets. On a lattice the isomorphism
\eqref{eq:unit} identifies this operation with restriction along
\[
             \delta_u:\Pi^J\longrightarrow\Pi^I,\qquad
             (g_j)_j\longmapsto(g_{u(i)})_i .
\]
Integral evaluation of the repeated tuple is the evaluation of this
restriction, as can be checked on the external torsors of
Proposition~\ref{prod}. Hence both operations together define a functor
$\operatorname{res}_u$ on matched bundles.

\begin{proposition}\label{repeat}
For $v\in\Z^J$ set
\[
     (u_*w)_j=\sum_{u(i)=j}w_i,\qquad
     (u_!W)_v=\bigoplus_{u_*w=v}\operatorname{Res}_{\delta_u}W_w .
\]
There are canonical tensor isomorphisms
$\operatorname{res}_u\cH(W)\simeq\cH(u_!W)$, compatible with successive
repetitions and with the synchronized shifts.
\end{proposition}
\begin{proof}
All fractional ideals above $j$ restrict to the same ideal $\K_j$.
Multiplication adds their exponents. Regroup the direct sum by the
resulting weights, keeping the summands labelled by the original $w$.
Two successive regroupings and the direct one have the same indices
and the same products of fractional ideals. The tensor compatibility is
the distributivity isomorphism for these sums. Translating $j$ by $n$
translates all its copies by $n$. The corresponding $Q$-factors in
Proposition~\ref{shifts} multiply to $Q_j(n)^{(u_*w)_j}$, which proves
the last assertion.
\end{proof}

Only synchronized shifts preserve a specified repetition in general.
There is also a reason for using surjections. Forgetting the only label
at $q$ from a test with primes $p,q$ would require, in this construction,
a unital map from the $p$-Witt block to the product of the $p$- and
$q$-blocks. Composing with reduction in a residue field of the latter
would send the unit $q$ of the former to zero. This argument concerns
the integral scalar map and does not apply after arbitrary changes of
coefficients.

\subsection{Which maps appear at a collision?}
The change in Hom groups has two sources, which can be separated
integrally. Write $G=\Pi^I$ and $H=\delta_u(\Pi^J)\subset G$. For a
pair of weights put $A_{vw}=\Hom_\Z(W_w,V_v)$ with its usual conjugation
action. Write $\Hom_I$ and $\Hom_J$ for morphisms of matched bundles
before and after restriction, respectively.

\begin{corollary}\label{jump}
For $W,V\in\mathcal C_I^0$ the natural map
\[
 \Hom_I(\cH(W),\cH(V))\longrightarrow
 \Hom_J(\operatorname{res}_u\cH(W),\operatorname{res}_u\cH(V))
\]
is injective with free abelian cokernel canonically identified with
\[
 \bigoplus_w A_{ww}^{H}/A_{ww}^{G}
       \ \oplus\
 \bigoplus_{\substack{v\ne w\\u_*v=u_*w}} A_{vw}^{H}.
\]
\end{corollary}
\begin{proof}
The total degree is preserved under $u_*$. Apply Theorem~\ref{hom}
before and after Proposition~\ref{repeat} and expand the sums in each
new weight, using the original summands. On a diagonal block the map
is inclusion of invariants. The off-diagonal blocks displayed above
are precisely those having no source. If a positive multiple of an
element is fixed by $G$, so is the element, by torsion-freeness of
$A_{ww}$. The invariant submodule is therefore saturated. This gives
the assertion over $\Z$.
\end{proof}

For the first summand alone take two legs, both at weight zero. Let the
source and target carry the same nontrivial quadratic character in
the first and second slot respectively. For instance one can use
$\Q(\sqrt{-23})/\Q$, whose discriminant is $-23$. There is no nonzero
equivariant map before collision, whereas after collision the Hom group
is $\Z$. For the second summand alone take trivial actions on two
distinct weights becoming equal. The calculation below exhibits this
case in a chain of modifications.

\subsection{Keeping the intermediate bundles}
Fix a boundary lattice $C$ and a finite ordered list of translated
mark ideals $J_1,\ldots,J_s$. An ordered modification is a chain of
matched bundles with identified boundary $C$, together with isomorphisms
\[
              g_k:M_{k-1}[1/J_k]\xrightarrow{\sim}M_k[1/J_k],
              \qquad (g_k)_{\E}\alpha_{k-1}=\alpha_k .
\]
An isomorphism of chains is an isomorphism at every vertex respecting
the arrows and the boundary identifications. We allow prescribed endpoints.
A Frobenius endpoint condition, if specified, is an additional condition
on this diagram.

\begin{proposition}\label{chain}
Given an initial matching and a chain of module modifications, there
is a unique extension of the matching along the chain. For prescribed
terminal matching it exists exactly when
\[
                  \alpha_s=(g_s)_{\E}\cdots(g_1)_{\E}\alpha_0 .
\]
The equivalence of Proposition~\ref{comparison} identifies the groupoids
of ordered modifications, compatibly with endpoints, concatenation and
composition away from the product ideal.
\end{proposition}
\begin{proof}
Use the displayed compatibility at each step as the definition of the
next matching. Every $J_k$ is invertible over $\E$, so this is an
isomorphism. The recursion commutes with isomorphisms at the vertices.
Changing the boundary by the equivalence leaves the recursion unchanged.
Concatenating two chains with a chosen identification of the middle
vertex amounts to transporting the second chain along this identification.
Equivalently the groupoid is the fibre product of the two chain groupoids
over the middle bundle, in the sense of groupoids. Inverting the product
of the ideals makes every arrow an isomorphism on the same domain.
Associativity of composition there gives compatibility with forgetting
vertices. All bracketings of concatenation retain the same list, with
the empty list as unit.
\end{proof}

This proves the remaining assertions of Theorem~\ref{main}. If the two
successive ideals are comaximal, one can recover the middle bundle from
the composite and the endpoints. On the complement of the first divisor
use the source, and on the complement of the second use the target.
These opens cover by comaximality, and the composite identifies them on
their intersection. In one Witt block two distinct marked divisors may
both pass through the closed point of a local ring. Distinctness of
the marks then gives no such cover.

\subsection{A three-leg calculation}
Take trivial coefficients and let
\[
           L=T^{(1,-1,0)},\qquad N=T^{(0,1,-1)} .
\]
Translate the first and then the second mark by one step, writing
the arrows in the inverse orientation to Definition~\ref{def:sht}.
The embedded lattices are
\[
 L\oplus N\ \dashrightarrow\
 \wt{\Id}_1 L\oplus N\ \dashrightarrow\
 \wt{\Id}_1\wt{\Id}_2^{-1}L\oplus\wt{\Id}_2 N .
\]
Here juxtaposition denotes tensor product. Repeat the label $b$ in
positions $1$ and $2$ and set $N'=\wt{\K}_b\wt{\K}_3^{-1}$. The chain
becomes
\begin{equation}\label{excursion}
 \one\oplus N'\ \dashrightarrow\
 \wt{\Id}_b\oplus N'\ \dashrightarrow\
 \one\oplus\wt{\Id}_b N'.
\end{equation}
In bases compatible with a generator $\xi_b$ of $\Id_b$ the two matrices
and their composite are
\[
 \begin{pmatrix}\xi_b^{-1}&0\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}\xi_b&0\\0&\xi_b^{-1}\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\0&\xi_b^{-1}\end{pmatrix}.
\]
Thus replacing the first summand by the constant chain gives the same
composite. The two chains with fixed source are not isomorphic. Such an
isomorphism would be the identity at the middle vertex over $\E$, hence
would identify the embedded middle lattices. The proper ideal
$\Id_b$ is distinguished from $\A$ by reduction at the mark on a
one-block field test.

After full collision $N'$ also becomes the unit. By Theorem~\ref{hom}
the endomorphism ring of the initial bundle has changed from
$\Z\oplus\Z$ before either repetition to $\operatorname{Mat}_2(\Z)$.
The original summands have become isomorphic, but the intermediate
lattice still remembers the first modification. The same calculation
explains the multiplicities of repeated positive steps. A power $J^m$
has successive layers $J^a/J^{a+1}$ for $0\le a<m$ in $\A/J^m$.
Inverting $J$ removes every one of them.

\subsection{An obstruction to interchanging two steps}
We finish with a local calculation about the meaning of order. It takes
place in a family of elementary modifications on a formal disc. Its
conclusion concerns a proposed regular interchange of the two steps,
not the existence of the commuting rational comparisons in
Proposition~\ref{shifts}.

\begin{proposition}\label{swap}
Over a field $k$, the interchange of a lower and an upper elementary
modification at distinct points of the affine line does not extend to
a morphism of the full spaces of ordered modifications over the
collision, even in rank two with fixed source.
\end{proposition}
\begin{proof}
Let $R=k[[x]]$ and take the two sections $t=0$ and $t=x$ of the affine
line over $R$. In the free source with basis $e_1,e_2$ make the lower
modification with basis $f_1=te_1$, $f_2=e_2$. At $t=x$ choose the
upper modification in the line generated by $f_1+cx f_2$ for $c=0,1$.
Explicitly one adjoins
\[
                          \frac{f_1+cx f_2}{t-x}
\]
to the lowered module. This element together with $f_2$ forms a basis
of the upper module. The two families give the same ordered chain at
$x=0$, since the chosen line in the lowered fibre specializes to $[1:0]$
in both cases.

Over $k((x))$ the sections are disjoint. The upper modification made
first must have line $[x:cx]=[1:c]$ in the original fibre at $t=x$.
The two constant lines have distinct limits in the separated projective
line parametrizing the first upper step. A morphism extending interchange
would assign both limits to the same special chain. This is impossible.
\end{proof}

The calculation is local to this parameter space. Applying it to another
moduli problem requires a family there with these elementary modification
parameters. In particular it does not rule out a comparison after adding
a flag or passing to a category of sheaves.

The companion paper \cite{Chains} computes the graph closure of
the interchange in this example. In the case of an upper line
the graph is a blow-up, and for higher ranks the incidence equations
give a linked Grassmannian. That calculation also shows how to
retain a closed staircase by adjoining inverse steps. Neither
construction supplies a section of the graph over the original
parameter space.
\section{Further questions}

The model separates two problems. First, one can ask for a construction
of the arithmetic specialization maps from an independently specified
space. Theorem~\ref{image} reduces one version of this problem to
\eqref{special} and the choice of which germs to retain. Even if every
arithmetic diagonal occurs in the support of a punctured neighbourhood,
it remains to show that the geometric functor has no extra germs.
Proposition~\ref{binary} indicates where lifting through quotients enters
such a proof.

Second, one can ask which matched bundles admit partial shifts.
Definition~\ref{def:sht} gives a test at a single divisor, and
Proposition~\ref{shifts} solves it for \eqref{eq:H}. A classification
would have to control lattices beyond these sums of weighted arithmetic
bundles. Even in this explicit family, \eqref{excursion} shows why a
classification of endpoints would not suffice for ordered modifications.
A theory of fusion would additionally require a specification of the
sheaves on the modification spaces and of their specialization at a
collision. These questions remain open in the present treatment.


\begin{thebibliography}{SGA4}
\bibitem[AR94]{AR}
J.~Ad\'amek and J.~Rosick\'y,
\emph{Locally presentable and accessible categories},
London Mathematical Society Lecture Note Series 189,
Cambridge University Press, 1994.

\bibitem[BMS18]{BMS}
B.~Bhatt, M.~Morrow and P.~Scholze,
\emph{Integral $p$-adic Hodge theory},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{128} (2018), 219--397.
\href{https://arxiv.org/abs/1602.03148}{arXiv:1602.03148}.

\bibitem[Cho]{Cho}
P.~Chojecki, \emph{Arithmetic shtukas with moving legs and arithmetic descent},
\href{https://www.ulam.ai/archive/arithmetic_shtukas.pdf}{preprint}.

\bibitem[DA26a]{DA}
L.~Duchet-Annez, \emph{Two-leg profinite comparison over the rational integers},
\href{https://hexagonmath.org/2612.03944v1}{Hexagon 2612.03944v1}, 2026.

\bibitem[DA26b]{DT}
L.~Duchet-Annez, \emph{Tensor factorization and perfect kernels in two-leg
profinite comparison},
\href{https://hexagonmath.org/2612.04307v1}{Hexagon 2612.04307v1}, 2026.

\bibitem[DA26v1]{First}
L.~Duchet-Annez, \emph{Arithmetic collision geometry and generalized
absolute shtukas}, first version,
\href{https://hexagonmath.org/2612.05608v1}{Hexagon 2612.05608v1}, 2026.
\bibitem[DA26c]{Links}
L.~Duchet-Annez, \emph{Intrinsic characterization of arithmetic gluing},
\href{https://hexagonmath.org/2612.05618v1}{Hexagon 2612.05618v1}, 2026.

\bibitem[DA26d]{Chains}
L.~Duchet-Annez, \emph{Hecke modifications and collision obstructions
in arithmetic geometry},
\href{https://hexagonmath.org/2612.05616v1}{Hexagon 2612.05616v1}, 2026.

\bibitem[DA26e]{Single}
L.~Duchet-Annez, \emph{Single-prime gluing does not produce independent
arithmetic directions},
\href{https://hexagonmath.org/2612.06087v1}{Hexagon 2612.06087v1}, 2026.

\bibitem[Pay08]{Payne}
S.~Payne, \emph{Moduli of toric vector bundles},
\href{https://arxiv.org/abs/0705.0410}{arXiv:0705.0410}.
\bibitem[Sch12]{Perf}
P.~Scholze, \emph{Perfectoid spaces},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{116} (2012), 245--313.
\href{https://arxiv.org/abs/1111.4914}{arXiv:1111.4914}.

\bibitem[SP]{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\href{https://stacks.math.columbia.edu/tag/08HQ}{Tag 08HQ}
and \href{https://stacks.math.columbia.edu/tag/0BJF}{Tag 0BJF}.
\bibitem[SGA1]{SGA1}
A.~Grothendieck et al., \emph{Rev\^etements \'etales et groupe fondamental},
S\'eminaire de G\'eom\'etrie Alg\'ebrique du Bois Marie 1960--61,
Lecture Notes in Mathematics 224, Springer, 1971.
\href{https://arxiv.org/abs/math/0206203}{Revised edition}.

\bibitem[SGA4]{SGA}
M.~Artin, A.~Grothendieck and J.-L.~Verdier (eds.),
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas},
S\'eminaire de G\'eom\'etrie Alg\'ebrique du Bois Marie 1963--64,
Lecture Notes in Mathematics 269, 270, 305, Springer, 1972--73.

\bibitem[Sch17]{Dia}
P.~Scholze, \emph{\'Etale cohomology of diamonds},
\href{https://arxiv.org/abs/1709.07343}{arXiv:1709.07343}.

\bibitem[Sch18]{Sch}
P.~Scholze, \emph{$p$-adic geometry},
Proceedings of the International Congress of Mathematicians, Rio de Janeiro,
2018, Vol.~I, 899--934.
\href{https://arxiv.org/abs/1712.03708}{arXiv:1712.03708}.

\bibitem[SW20]{SW}
P.~Scholze and J.~Weinstein, \emph{Berkeley lectures on $p$-adic geometry},
Annals of Mathematics Studies 207, Princeton University Press, 2020.

\bibitem[Sha21]{Shah}
J.~Shah, \emph{Recollements and stratification},
\href{https://arxiv.org/abs/2110.06567}{arXiv:2110.06567}.
\end{thebibliography}
\end{document}